\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Sharp discrepancy for conjugacy classes and joint Frobenius distributions},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{USp}}

\newcommand{\HH}{G^\circ}

\newcommand{\calF}{\mathcal F}

\newcommand{\calB}{\mathcal B}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Sharp discrepancy for conjugacy classes\\and joint Frobenius distributions\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We determine the optimal discrepancy of eigenangle boxes in $\Sp(2g)$ from bounds $B$ on normalized character moments. It is of order $B^{1/(2g)}$ for every $g$. For a compact Lie group we give a rule for the power and the logarithm in terms of the coroots seen by the facet normals. For balls in the space of conjugacy classes we obtain a different sharp law, uniform up to the walls, and determine the threshold for an empty ball. A single coupling attains the resulting local displacement scales simultaneously. We give sharp discrepancy estimates for trace disks all along the boundary of the $\SU(n)$ trace figure, through the transition to a cusp, and at every fixed interior point. Two exceptional zero fibers occur among the unitary and symplectic trace laws. The applications to hyper-Kloosterman sums are unconditional. Under the reciprocity and zero theorems of the arithmetic tensor curve we obtain joint Frobenius estimates in short intervals, including a joint law for elliptic curves at all places above one prime. For $\Sp(2g)$ the saving in the long-interval exponent for angle boxes improves from $1/(2g^2+2)$ to $1/(4g)$. The lower bounds concern the strength of the moment information. We also realize them on positive proportions of distinct primes in the semisimple case.

\section{The discrepancy problem}\label{intro}

Let $G$ be a compact Lie group with Haar probability $\mu$. Write $\chi_\pi$ and $d_\pi$ for the character and dimension of an irreducible unitary representation. For $0<B<1/2$ consider all probability measures $\nu$ on $G$ such that
\begin{equation}\label{test}
             \left|\int_G \chi_\pi\dd\nu\right|\le B d_\pi
                     \qquad(\pi\ne\mathbf 1).
\end{equation}
We test $\nu$ on sets invariant under conjugation. Thus we can average $\nu$ by conjugation throughout. The same question with only the tests of frequency at most $M$ will be important. For a connected group frequency means the norm of the highest weight for a fixed invariant metric. In general we use a constituent on $H=\HH$, with the metric invariant under all of $G$. The constituents are conjugate, so they give the same norm. We allow $M=\infty$ and set $1/\infty=0$.

Consider first the two angles of $\Sp(4)$. The dimension in the Weyl formula is proportional to
\[
             u_1u_2(u_1-u_2)(u_1+u_2),
\]
where $u$ is the highest weight shifted by the half-sum of the positive roots. Localizing both angles to accuracy $1/N$ can cost $N^4$. Near a vertical side, however, only $u_1$ has to be as large as $N$. Three factors grow. Near a corner, if the two resolutions are $N_1\ge N_2$, the cost is $O(N_1^3N_2)$ and the area is $O(1/(N_1N_2))$. The fourth factor is expensive only on a small part of the boundary. We shall also show how to recover all three powers in a lower bound, despite the tests in directions where several dimension factors are small.

\begin{theorem}\label{classical}
For $G=\Sp(2g)$ let $0\le\theta_1\le\cdots\le\theta_g\le\pi$ denote the angles of the pairs of eigenvalues $\ee^{\pm i\theta_j}$. For $G=\SU(n)$, $n\ge2$, order the $n$ angles in $[0,2\pi)$. Write $\calB$ for the sets defined by putting each ordered angle in an interval. Under \eqref{test} through frequency $M\ge1$,
\[
 \sup_{\nu}\sup_{C\in\calB}|\nu(C)-\mu(C)|
 \asymp_G \frac1M+
 \begin{cases}
    B^{1/(2g)} & G=\Sp(2g),\\
    B^{1/n} & G=\SU(n).
 \end{cases}
\]
Either convention on interval endpoints is allowed. One fixed box suffices for the lower bound in each group. The laws in that bound can have bounded densities.
\end{theorem}

The dependence on the orientation is essential. A generic oblique plane in type $C_g$ sees all $g^2$ factors. In a product of $k$ copies of $\SU(2)$ a coordinate box has discrepancy of order $\sqrt B\,\log^{k-1}(2/B)$ for the full set of tests, by Grenfell \cite[Theorem 1]{Gren}. A ball of fixed small radius in the same $k$ angles has discrepancy of order $B^{2/(3k+1)}$. In two angles the disk is therefore harder to measure than the rectangle. These orders describe worst errors compatible with the same information.

\subsection{The two rules}

Here are the rules for connected $G$ in ordinary maximal torus coordinates. Section~\ref{torus} gives the coordinates and the list of vectors for any component of any compact Lie group. Write $s$ for the rank, $h$ for the number of positive roots, and $v_1,\ldots,v_h$ for the positive coroots. A normal is a nonzero linear form $a$ on the Lie algebra of the torus. Put
\[
        I(a)=\{j:a(v_j)\ne0\}.
\]
For a fixed finite nonempty list of normals let $m$ be the largest cardinality of $I(a)$. If $m>0$, let $k$ be the largest number of pairwise disjoint sets of size $m$ among the $I(a)$. If $m=0$, take $k$ to be the rank of the list of normals. Define
\begin{equation}\label{rates}
 R_{m,k}(b)=
 \begin{cases}
 b^{1/(m+1)}\log^{k-1}(2/b) & m>0,\\
 b\log^k(2/b) & m=0
 \end{cases}
 \qquad (0<b\le1).
\end{equation}

\begin{theorem}\label{flat}
In a fixed coordinate patch of the torus consider a bounded number of affine inequalities with the given normals, either weak or strict, combined by Boolean operations. One may use a fixed smooth weight supported inside the patch. The discrepancy on the torus, after lifting both measures uniformly over the finite fibers of the map to conjugacy classes, is
\[
                    O\big(M^{-1}+R_{m,k}(B)\big).
\]
The bound is uniform in all offsets. It applies also to class sets whose full inverse image has this description in finitely many patches, with the rule applied in each patch.

In a regular patch projecting injectively, the order is sharp for a suitable fixed intersection of half-spaces with a smooth weight. For any fixed full-dimensional simple polytope compactly contained in such a patch the unweighted order is sharp with $m$ taken over its facets and $k$ taken over families as above having a common face.
\end{theorem}

A regular patch here avoids the zeros of the Weyl denominator and the fixed points of the nonidentity transformations of the effective finite action. A simple polytope in dimension $s$ has exactly $s$ facets through each vertex. For a bounded full-dimensional polytope with $m=0$ the order uses $k=s$. The implicit constants may depend on the group, patch, normals, number of inequalities and smooth weight. In the fixed-polytope assertion they may depend on the polytope. A hyperplane carrying mass for $\nu$ is allowed.

For a ball write $U(t,r)$ for the image of the radius $r$ ball about $t$ in the flat torus in the space of conjugacy classes, or its inverse image in $G$. The metric is Weyl invariant. Write $e^{i\beta(t)}$ for a root character, and put
\begin{equation}\label{scales}
 \begin{split}
 S&=\prod_{\beta>0}\big(|1-\ee^{i\beta(t)}|+r\big),\qquad
 V=r^s S^2,\qquad L=r^{s+h}S,\\
 D&=s+2h,\qquad
 \Psi_D(b)=
 \begin{cases}
 b^{2/(D+1)}&D>1,\\
 b\log(2/b)& D=1 .
 \end{cases}
 \end{split}
\end{equation}
Set $\Psi_D(b)=1$ for $b>1$. We assume $s>0$ and $0<r<r_0(G)$.

\begin{theorem}\label{round}
Uniformly in $t,r$ we have $\mu(U)\asymp V$ and
\begin{equation}\label{loss}
 \sup_\nu \frac{\mu(U)-\nu(U)}{\mu(U)}
 \asymp \min\left\{1,\frac1{Mr}+\Psi_D(B/L)\right\}.
\end{equation}
If $Mr\ge1$ and $B\le L$, the same estimate holds with the absolute value in the numerator. There is a law giving $U$ mass zero if either $Mr\le c$ or $B\ge C L$, for constants $c,C>0$ depending only on the group and metric. These assertions apply to open and closed balls.
\end{theorem}

At a fixed regular center the threshold $L$ has order $r^{s+h}$. At the identity it has order $r^{s+2h}$. A moving center pays one intermediate factor for each nearby wall. The upper bound uses only a weighted volume estimate for a thin shell. For sharpness we differentiate a thin patch in every coroot direction. This cancels the entire dimension polynomial in the moment tests. To empty a ball we replace the derivatives by translations, chosen to keep the resulting measure positive even at intersecting walls.

\subsection{Joint Frobenius distributions}

Let $F$ be a number field. Use the group $Z_F=\R\times K_F$ of the arithmetic tensor curve \cite{VII,VIII} and any fixed continuous quotient $K_F\to G$ onto a compact Lie group. Denote the image of the inverse first return at a good finite place $v$ by $g_v$ up to conjugacy, and the norm by $q_v$. Omit a fixed finite set containing the bad places. For $X\le y\le2X$, $1\le H_0\le X$, put
\[
  \nu_y=\frac{1}{H_0}\sum_{y<q_v\le y+H_0}(\log q_v)\delta_{g_v}.
\]
Write $\|\cdot\|_\infty$ for the supremum over $y$ and $\|\cdot\|_2$ for root mean square with measure $\dd y/X$. Set
\begin{equation}\label{time}
    T_\infty=\frac{H_0}{\sqrt X\log(2X)},\qquad
    T_2=\frac{\sqrt{H_0}}{\log(2X)}.
\end{equation}

\begin{theorem}\label{primes}
Use the reciprocity and zero theorems \cite[Theorems 1.1 and 1.2]{VIII}, \cite[Theorems 1.1 and 1.2]{VII}. For $p=\infty,2$ put $T=T_p\ge2$.
For the polyhedral events of Theorem~\ref{flat} with $m>0$,
\[
       \left\|\sup_C |\nu_y(C)-\mu(C)|\right\|_p
               \ll R_{m,k}(1/T).
\]
Here the supremum allows all offsets with the fixed list of normals, with the uniform choice of $k$. For balls as in Theorem~\ref{round} with $D>1$, fix $r$ and $L_0$ with $TL_0\ge2$. Then
\[
 \left\|\sup_{t:\,L(t,r)\ge L_0}
 \frac{|\nu_y(U(t,r))-\mu(U(t,r))|}{\mu(U(t,r))}\right\|_p
 \ll (T L_0)^{-2/(D+1)}.
\]
All constants may depend on the fixed arithmetic data. The assertions hold also with ordinary counts divided by $\int_y^{y+H_0}\dd u/\log u$.
\end{theorem}

In particular, for the full symplectic group the ordinary counting discrepancy through $X$ for ordered angle boxes is
\begin{equation}\label{symplectic}
                  O\left(X^{-1/(4g)}\log^{1/(2g)}(2X)\right).
\end{equation}
Pham \cite[Theorem 1.4, Weyl-chamber boxes]{Pham} gives the saving $1/(2g^2+2)$ with logarithmic factors. For $g=2$ the exponent improves from $1/10$ to $1/8$. The ratio of the savings grows without bound. The improvement comes from the different roles of the coroots. For a generic orientation the count of all positive roots in the earlier bound gives the correct power of the moment tolerance.

Bucur, Fit\'e and Kedlaya \cite{BFK} use torus approximation for connected groups. Amri \cite[Theorem 4.1]{Amri} obtains the dimension exponent for sets with controlled boundary. See also the spectral brackets for moving families in \cite[Section 3]{ElK}. For connected groups, fixed balls and long intervals our power in the ball estimate agrees with that exponent. Chen \cite[Section 13]{Chen} and Grenfell \cite{Gren} exploit different resolutions at the sides of a product. Shunia \cite[Theorems 1.1, 1.2 and 7.1]{Shu} proves short-interval estimates including moving boxes in products of $\SU(2)$ and estimates for general regions. We use his smooth prime-interval estimate. The present results distinguish the directions of the faces in a general root system, treat the approach to arbitrary walls, and give matching moment obstructions. The lower bounds will also be realized by subsets of distinct primes. They make no assertion of a matching error for the sequence of all primes.

\subsection{Local transport and the change of scale under trace}

Assigning mass to individual classes is more restrictive than finding one class in each ball. Theorem~\ref{trans} gives one coupling which moves each point $t$ by at most a constant times $M^{-1}+R_B(t)$, where $L(t,R_B(t))=B$. This holds at both ends of the same assignment, with optimal order at every prescribed point. In the range $D>2$ the assignment also attains the sharp global orders for all Wasserstein distances. Theorem~\ref{alloc} gives the corresponding allocation of prime classes, including estimates averaged over the location of a short interval. For the development of the global transport problem see \cite{BC,Rah,Om,OM}. In particular the connected all-frequency global estimates and the use of a dilation flow are from \cite{Om}.

A trace disk illustrates why the local geometry matters. For $\SU(3)$ the possible traces fill a deltoid. A small disk of radius $r$ at a fixed interior point has Haar mass of order $r^2$. At a smooth boundary point the order is $r^{5/2}$, and at a cusp it is $r^4$. With all tests, the respective moment tolerances at which a constant fraction of that mass can be lost are of orders
\[
                            r^5,\qquad r^{9/2},\qquad r^4 .
\]
Thus the smallest of the three masses can be detected with the weakest moment information. At a cusp the map from angles to trace has zero derivative. Even a very small target there includes a much wider region of angle space.

For all $n\ge3$, let $d$ be the smaller angular separation of the two eigenvalues above a boundary point, with $d=0$ at a cusp. Theorem~\ref{edge} gives the exact order of the empty-disk threshold
\[
                            \frac{r^{n^2/2}}{d+\sqrt r}.
\]
The Haar mass has two transitions as the point moves, but only one of them survives in this formula. The obstruction uses a harmonic polynomial to remove a full spherical layer, including the collisions. For fixed interior points, Theorems~\ref{inside} and \ref{real} give the sharp discrepancy of complex and real traces. At zero the four-dimensional representations of $\SU(4)$ and $\Sp(4)$ give different powers from all other interior points of their respective trace figures. In both cases a curved fiber has become a union of flat pieces.

Section~\ref{cycles} also uses the returning sheets of \cite[Lemma 2.1]{VI}. For elliptic curves in any finite extension, the error for simultaneous trace intervals over a single lower prime depends on the longest cycle on geometric isogeny classes. This cycle can be shorter than the residue degree.

The compact group results apply directly to the finite field character estimates of Fu, Lau and Xi \cite{FLX} and Katz \cite{Katz}. Section~\ref{finite} gives quantitative counts in shrinking targets for hyper-Kloosterman sums and compares the scales with \cite{KU,Om}. Section~\ref{selection} returns to number fields and constructs the equal-weight obstructions.

\section{Character formulas on a component}\label{torus}

We record which dimension factors enter the two estimates. A cycle of $l$ isomorphic simple factors permuted by a component gives a single set of torus coordinates. Each of its original coroots still occurs $l$ times in the dimension formula when counted on one factor. For example, if an involution swaps two copies of $\SU(2)$, the nonidentity component has one angle, Weyl density proportional to $\sin^2\theta$, and dimension factor $(j+1)^2$ for highest weight $(j,j)$. Thus $s=1$, $h=2$, and $D=5$ on that component.

Fix a conjugacy class of components of $G$, and let $\mathcal O$ denote their union. We measure events within $\mathcal O$ using Haar probability on all of $G$. Take a representative $u$ in one component. Multiplying $u$ by an element of $H$ makes its action on $H$ preserve a pinning. Lift the action to the finite central cover
\[
                 \widetilde H=Z(H)^\circ\times\prod_j H_j ,
\]
where the $H_j$ are simply connected and simple. The lift exists by functoriality on the center and the simply connected cover of the derived group. Write $\sigma$ for this automorphism. On $Z=Z(H)^\circ$ it has finite order since the action factors through $G/H$. On the other factors it permutes the pinned diagrams.

For each cycle $c$ of simple factors of length $l_c$, compose the automorphisms around the cycle to get a diagram automorphism $\kappa_c$ on one factor, with maximal torus $T_c$. Use the flat torus
\begin{equation}\label{tor}
       \mathbb T=Z/(1-\sigma)Z \times
                   \prod_c T_c/(1-\kappa_c)T_c ,
       \qquad E=\operatorname{Lie}(\mathbb T),\quad s=\dim E .
\end{equation}
We write it additively, use an invariant Euclidean metric, and use probability measure $\dd t$ on it. Write a torus character as $\ee^{i\xi(t)}$, so the dual lattice includes the normalization of the period. Use the ordinary roots if $\kappa_c=1$ and the roots of the orbit group of $\kappa_c$ otherwise. Use these roots, one list per cycle, for the product defining $S$ in~\eqref{scales} and for the real Weyl denominator
\[
                     A(t)=\prod_{\beta>0}2\sin(\beta(t)/2).
\]
On the simply connected factors the half-sum $\rho$ of these positive roots is a character. One can equivalently do all computations with sine factors on local lifts and their product on the torus.

For each positive coroot on the chosen factor of $c$, project the coroot to the quotient Lie algebra in~\eqref{tor} and list it $l_c$ times. This gives $v_1,\ldots,v_h$. In particular $h$ is the number of positive roots of $H$. Put
\[
        P(\xi)=\prod_{j=1}^h\xi(v_j),\qquad
        P(\partial)=\prod_{j=1}^h\partial_{v_j}.
\]
An empty product is one. The following facts also specify the coordinate conventions in the statements of the theorems.

\begin{lemma}\label{weyl}
There is a finite group $\calF$ of affine isometries on $\mathbb T$ such that $\mathbb T/\calF$ parametrizes the conjugacy classes in $\mathcal O$. The invariant lift of $\mu|_{\mathcal O}$ is $c_0 A^2\dd t$ for a fixed $c_0>0$. Each transformation preserves the absolute value of $A$ and permutes the factors defining $S$ in absolute value. Its linear part permutes the $v_j$ up to sign.

For each $\pi$ of frequency $N_\pi$ the restriction of $A\chi_\pi$ to these coordinates is a sum of a bounded number of exponentials with bounded coefficients. At every frequency $\xi$ so used,
\begin{equation}\label{symb}
          1+|\xi|\asymp1+N_\pi,\qquad
          |P(\xi)|\asymp d_\pi .
\end{equation}
Each frequency corresponds to a bounded number of $\pi$. All bounds here and below may depend on $G$.
\end{lemma}

\begin{proof}
The conjugation action of $H$ on $Hu$ lifts to $\sigma$-twisted conjugation $x\mapsto a x\sigma(a)^{-1}$ on $\widetilde H$. On a cycle identify the factors by the pinned isomorphisms, putting the diagram automorphism on the last link. Successive choices of $a$ make all but one entry the identity. The remaining product is defined up to $\kappa_c$-twisted conjugation. Under product Haar measure that product is Haar. The center gives the first quotient in~\eqref{tor}.

For the simple simply connected factors use the twisted conjugacy theorem and Jantzen's character formula in \cite[Propositions 3.9, 3.10 and 4.8]{Zer}. The fixed torus modulo its intersection with $(1-\kappa_c)T_c$ is $T_c/(1-\kappa_c)T_c$. The acting Weyl group is the fixed Weyl group $W_c^{\kappa_c}$. For a $\kappa_c$-invariant highest weight $\lambda$, the trace with the intertwiner fixing the highest line is the character of highest weight $\lambda$ of the orbit group. Its denominator uses the orbit roots. In particular the half-sum of the positive roots is the original $\rho_c$ viewed as an invariant weight \cite[Lemma 2.9]{Zer}. This convention includes type $A_{2n}$ with its nontrivial diagram action. Orthogonality against the trivial character gives the orbit Weyl density, since these characters span the continuous class functions densely. Alternatively the nontrivial twining traces integrate to zero by integrating the original representation against Haar.

The finite central kernel contributes central translations. For a component stabilizing $Hu$, choose a representative $a$ preserving the pinning. Its action on $H$ commutes with $\sigma$, since the commutator is inner and preserves the pinning. Hence $aua^{-1}u^{-1}$ belongs to $Z(H)$ and lifts centrally. This action on the parameter torus is a diagram action and a central translation, with the induced automorphism on the central torus. Different lifts differ by the finite kernel. Together with the twisted Weyl groups these maps have finite image. Indeed, after taking the quotient by the finite kernel translations and the twisted Weyl groups, the remaining action factors through the finite component stabilizer. An affine isometry acting trivially on this quotient agrees on an open set, and thus everywhere, with a member of the finite group already divided out. The metric may be chosen invariant under the linear parts. Central translations are killed by the orbit roots, since those are integral combinations of the original roots. This proves the assertions about $\calF$ and Haar measure.

Upon restriction to $H$, the isotypic summands of $\pi$ form a single orbit with constant multiplicity. Both the number of summands and the multiplicity are bounded by $[G:H]$, by induction from a constituent. Only the summands stable under $u$ contribute to the trace at $xu$. On such a summand the action of $u$ is a normalized intertwiner tensored with a unitary matrix on the multiplicity space. On one cycle the trace of a cyclic permutation with operators is the trace of their product. This is exactly the twining trace just used. The central factor supplies an exponential. Multiplication by $A$ now gives frequencies with components $w_c(\lambda_c+\rho_c)$ for $w_c\in W_c^{\kappa_c}$ and the central weight. 

By the ordinary dimension formula the constituent has dimension
\[
      \prod_c \left(
       \prod_{\alpha>0\ {\rm on}\ H_c}
       \frac{(\lambda_c+\rho_c)(\alpha^\vee)}{\rho_c(\alpha^\vee)}
       \right)^{l_c}.
\]
The fixed Weyl group permutes the original coroots up to sign, so this gives~\eqref{symb}. The evaluation of $\rho_c$ shows that every projected coroot is nonzero. The frequency determines the constituent up to boundedly many choices. Its induction to $G$ contains at most $[G:H]$ different irreducibles by dimension. This proves the last assertion.
\end{proof}

In the connected case one may use the maximal torus of $G$ itself, lifting through the finite cover in the proof if necessary. The metric on the cover is pulled back. The use of the full finite fiber in Lemma~\ref{weyl} deals with extra stabilizers on the quotient.

\begin{lemma}\label{cost}
Let $f$ be a smooth function on $\mathbb T$, averaged over $\calF$ to define a class function $f^\#$ on $\mathcal O$ and extended by zero. Write $a_\pi=\int_G f^\#\overline{\chi_\pi}\dd\mu$. Then
\begin{align}
  \sum_\pi d_\pi |a_\pi|
     &\ll \sum_{\xi\in\mathbb T^\vee}|P(\xi)|\,|\widehat{Af}(\xi)|,\label{lone}\\
  \sum_{N_\pi\le R} d_\pi |a_\pi|
     &\ll (1+R)^{D/2}\|Af\|_2,\qquad D=s+2h.\label{ltwo}
\end{align}
If $f$ has torus frequencies of size at most $R$, then $a_\pi=0$ for $N_\pi>C(1+R)$. If the relevant coefficients of $\nu-\mu$ satisfy~\eqref{test}, integration of $f^\#$ against $\nu-\mu$ costs at most $B\sum d_\pi |a_\pi|$.
\end{lemma}

\begin{proof}
In the integral for $a_\pi$ the average can be dropped by invariance. Pair $Af$ with $A\chi_\pi$ and apply Lemma~\ref{weyl}. For~\eqref{ltwo} use Cauchy--Schwarz, the $O((1+R)^s)$ lattice points in a ball, and $d_\pi\ll(1+R)^h$ on the terms present. Multiplication by $A$ shifts frequencies by a fixed finite set. Absolute uniform convergence follows from~\eqref{lone} and smoothness. Character completeness identifies the sum with $f^\#$ everywhere by continuity.
\end{proof}

The estimates also apply to a sum of packets before averaging. In particular they hold with a coefficient majorant taken uniformly over a family of translates if the absolute Fourier coefficients on the right of~\eqref{lone} have such a majorant. We shall use~\eqref{ltwo} differently for balls.

\section{Several scales meeting at a face}\label{flatupper}

We prove the upper bound in Theorem~\ref{flat}. Split a Boolean combination into a bounded number of disjoint cells. Combine parallel inequalities on a cell into one interval, possibly a half-line, a point or the entire line. Rescale the remaining distinct normals $a_i$ to unit length and write $I_i=I(a_i)$. Work with a smooth nonnegative cutoff supported in one chart. A general smooth weight is a difference of two such cutoffs.

For nonnegative integer levels $n=(n_i)$ let $J_b=\{i:n_i\ge b\}$ and put
\begin{equation}\label{twoflags}
    d(n)=\sum_{b\ge1}\rank\{a_i:i\in J_b\},\qquad
    f(n)=\sum_{b\ge1}\left|\bigcup_{i\in J_b} I_i\right|.
\end{equation}
Thus $d$ is the largest sum of levels on an independent sublist, by taking a basis greedily in order of decreasing level. Also $f=\sum_{j=1}^h \max_{i:j\in I_i} n_i$, with empty maximum zero.

\begin{lemma}\label{pack}
Multiply the cutoff by a product of smooth functions of $a_i(t)$. For $n_i>0$ let the $i$th function be supported on an interval of length $O(2^{-n_i})$ with derivatives of order $l$ bounded by $C_l2^{ln_i}$. At level zero assume just the derivative bounds, including order zero. The resulting packet $p_n$ satisfies
\[
              \int |p_n| A^2\dd t\ll 2^{-d(n)},\qquad
              \sum_\pi d_\pi |a_\pi(p_n)|\ll 2^{f(n)} .
\]
The second estimate holds for a coefficient envelope independent of the positions of the intervals. It still holds after convolution of $p_n$ on the torus with any probability kernel.
\end{lemma}

\begin{proof}
Complete the greedy basis by fixed forms of level zero. Only finitely many bases are needed. In the coordinates of the basis, rescale a selected coordinate $a_i$ by $2^{n_i}$ and recenter. The rescaled support is bounded. Each unselected form is a combination of selected forms of at least its own level, so all rescaled derivatives are bounded. This proves the volume bound and gives the Fourier envelope
\[
           C_N 2^{-d(n)}(1+|D_n^*\xi|)^{-N},
\]
where $D_n$ is the linear map from rescaled coordinates back to the original ones and $D_n^*$ is its transpose. The bound holds after convolution as in the statement. It also holds after multiplication by $A$ since $A$ is a fixed trigonometric polynomial and $\|D_n\|$ is bounded. For every $j$,
\[
 |\xi(v_j)|\ll (1+|D_n^*\xi|)\,2^{\max_{i:j\in I_i} n_i}.
\]
The number of dual lattice points with $|D_n^*\xi|\le R$, $R\ge1$, is $O(2^{d(n)}R^s)$ by packing fixed fundamental cells and using $\|D_n\|\ll1$. Summing with $N>s+h$ proves the assertion by~\eqref{lone}.
\end{proof}

\begin{lemma}\label{flag}
If $m>0$, then for $0<b\le1$ one has
\[
          \sum_{n\ge0}\min\{2^{-d(n)},b\,2^{f(n)}\}
                         \ll R_{m,k}(b).
\]
\end{lemma}

\begin{proof}
For a nonempty set $J$ put $d_J=\rank\{a_i:i\in J\}$, $f_J=|\bigcup_{i\in J} I_i|$. A basis of $J$ sees every coroot seen by $J$. Consequently $f_J\le m d_J$. If $m>0$ and equality holds, the basis consists of maximal normals with disjoint supports. A combination with two or more nonzero coefficients on this basis sees at least $2m$ coroots, which is impossible for a listed normal. Parallel forms were combined, so $J$ equals its basis and $|J|\le k$.

Fix the strictly nested chain of distinct nonempty $J_b$ in~\eqref{twoflags}. Let $u_J$ be their repetition counts. The sums $d,f$ are $\sum d_Ju_J,\sum f_Ju_J$. For $m>0$ at most $k$ members of the chain have equality. If their number is $q\ge1$, the number of choices on them with total rank weight $l$ is $O((1+l)^{q-1})$. For $0<b'\le1$,
\[
 \sum_{l\ge0}(1+l)^{q-1}\min(2^{-l},b'2^{ml})
       \ll (b')^{1/(m+1)}\log^{q-1}(2/b')
\]
by splitting at $\log_2(1/b')/(m+1)$. For $b'>1$ the sum is bounded. Apply this with $b'=b2^{d'+f'}$, where the primes denote sums over the strict inequalities, and multiply by $2^{-d'}$. The residual factor $2^{-(m d'-f')/(m+1)}$ is summable over the strict members. For $q=0$ the geometric mean bound
$\min(2^{-d},b2^f)\le b^{1/(m+1)}2^{-(md-f)/(m+1)}$
suffices.
\end{proof}

\subsection{Upper and lower approximations}

Assume $m>0$. Inside each open interval take successive differences of smooth interior cutoffs. More explicitly, use a nondecreasing smooth step $\varphi$ equal to zero through $1$ and one from $2$ on. Multiply the two steps $\varphi(2^n(x-a))$ and $\varphi(2^n(b-x))$ at level $n$ for the interval $(a,b)$, omitting any missing endpoint. Start with the level zero function. Each positive level difference is supported within $4\cdot2^{-n}$ of an endpoint and is a sum of at most two packets at that scale. The full nonnegative sum is the open interval indicator. For a point use zero throughout.

In the product keep the downward closed set of levels with $b\,2^{f(n)}\le 2^{-d(n)}$, using $b$ for the moment tolerance from now on. This gives a smooth lower approximation $p^-$. For every minimal excluded level $n$, add a smooth nonnegative majorant supported in the strips of width $O(2^{-n_i})$ at the endpoints for each $n_i>0$. Take it equal to the original cutoff on the necessary part of these strips, with the other coordinates unrestricted. This gives $p^+$. Indeed the full tail above $n$ in the product is bounded by these strips, since the coordinate sums are at most one. On an included interval endpoint, including a singleton, the missing mass is covered by the first excluded level along that coordinate axis. Thus $p^-\le p\le p^+$ for the weighted indicator $p$ with its prescribed endpoint conventions.

The weighted integral of the gap is $O(R_{m,k}(b))$ by Lemmas~\ref{pack} and~\ref{flag}. The character cost of either approximation, multiplied by $b$, satisfies the same bound. On minimal excluded levels the ratio $b2^{d(n)+f(n)}$ is at most $2^{1+h}$, by decreasing one positive coordinate. This explains why the extra majorants cost no more than the omitted volume. The estimates include a common summable coefficient envelope as in Lemma~\ref{pack}.

\subsection{Finite tests}

We give the details for a spectral cutoff. For real $N\ge1$ use an even nonnegative probability kernel $K_N$ on the flat torus with frequencies of size at most $C N$ such that, for every fixed $j$,
\begin{equation}\label{kernel}
 K_N(z)\ll_j N^s(1+N\dist(z,0))^{-j},\qquad
           K_N(z)\gg N^s\quad (|z|<c/N).
\end{equation}
Periodize the rescaled square of a real Schwartz function nonzero at the origin with compactly supported smooth Fourier transform, and normalize the integral. We can average over the finite linear group of the charts.

When $M$ is larger than a fixed constant take $N=c_1\min(M,b^{-1/(m+1)})$, increased to $1$ if necessary. Choose $c_1$ sufficiently small for Lemma~\ref{cost}. Smaller $M$ require only the trivial bound. Convolve both approximations with $K_N$. We explain how to bracket the original $p$ rather than $K_N*p$. In addition to $O(1/N)$ from the smooth weight, the error $|p-K_N*p|$ at a point is bounded by a constant times
\[
                 \sum_i (1+N\dist(t,\Pi_i))^{-j}
\]
within a slightly enlarged chart, where $\Pi_i$ are the boundary planes. Away from that chart the error is $O_j(N^{-j})$. These bounds follow by separating translations that cross a plane and applying~\eqref{kernel}. Each summand is majorized there by a constant times the sum of $2^{-lj} K_N*p_{i,l}$, $0\le l\le\lceil\log_2 N\rceil$, plus $O(1/N)$. Here $p_{i,l}$ is a smooth strip cutoff at width $C2^l/N$ with a fixed, slightly larger spatial cutoff. This follows from the lower bound in~\eqref{kernel} on a ball of radius $c/N$. A finite partition of unity allows the enlargements inside coordinate charts. Use a constant on the entire torus for the $O(1/N)$ term.

The corrections have total integral $O(1/N)$ and character cost $O(N^m)$ by Lemma~\ref{pack}, or by rescaling in just the normal coordinate. Add them for the upper approximation and subtract for the lower one. Since $bN^m\ll b^{1/(m+1)}$, we have obtained spectral brackets $p_M^\pm$ with frequencies through $M$ on $G$, satisfying
\begin{equation}\label{polybr}
   \int (p_M^+-p_M^-)\dd\mu+
          b\sum_{\pi}d_\pi\sup_{\rm offsets}|a_\pi(p_M^\pm)|
             \ll M^{-1}+R_{m,k}(b).
\end{equation}
In this display the brackets on $G$ are formed by fiber averaging and extension by zero, and the integral bound is uniform as well. For $M=\infty$ the same construction uses $N$ chosen by $b$.

\subsection{Normals missing every coroot}

Suppose $m=0$. Let $W\subset E$ be the span of the metric duals of the normals, of dimension $k$. All $v_j$ are in $W^\perp$. Convolve the weighted indicator itself with $K_N$ and use the preceding strip corrections, now of cost $O(1)$. We claim the convolved term has cost $O(\log^k(2N))$.

Write $\xi_V$ for orthogonal projection to a subspace $V$. Up to a fixed finite sum, the Fourier transform of the unaveraged weighted cell at $\xi$ is bounded in absolute value by
\begin{equation}\label{flags}
          C_J(1+|\xi_{W^\perp}|)^{-J}
                  \prod_{i=1}^k(1+|\xi_{W_i}|)^{-1}
\end{equation}
for flags $W_1\subset\cdots\subset W_k=W$, $\dim W_i=i$, from a fixed list. Here we identify vectors with covectors. To see this, first integrate by parts in $W^\perp$, where the cutoff is smooth. In $W$ integrate on the polyhedron in the direction of $\xi_W/|\xi_W|$ if $|\xi_W|\ge1$. A boundary term gives a factor $|\xi_W|^{-1}$ and an integral on a facet with frequency projected to its tangent space. Repeat on the derivative of the weight in the interior up to $k$ times. The interior remainder is then $O(|\xi_W|^{-k})$. Induct on dimension for the boundary terms. For $|\xi_W|<1$ use bounded volume on the support. Face volumes there are uniformly bounded, and all possible tangent spaces come from the fixed normals. Lower-dimensional cells have zero volume and need just the strip corrections.

Shifts by the frequencies of $A$ preserve this estimate up to constants. In a flag-adapted orthonormal basis each factor in the product is bounded by the reciprocal of one plus the absolute value of the corresponding coordinate. The factor $|P(\xi)|$ costs at most $C(1+|\xi_{W^\perp}|)^h$. Summing over $|\xi|\le CN+O(1)$ by comparison on lattice cells gives the claim for $J>h+s$. This proves~\eqref{polybr} also when $m=0$.

Taking $b=B$ proves the upper bound on each cell. For a fixed simple polytope use a smooth partition near its faces and in the interior, so only facets with a common face occur in a boundary patch. A patch with a smaller $m$ has a strictly better power of $B$. This gives the asserted local choice of $k$.

\section{Sharpness at intersecting faces}\label{flatlower}

We use a differential operator that cancels small as well as large dimension factors. This use of the Weyl dimension polynomial for a lower bound also occurs in \cite[Section 4]{Om}. Here the operator will act on a sum of packets with prescribed face integrals. In a regular open subset of the torus change the lifted Haar measure by the signed measure
\begin{equation}\label{derivpert}
                         A(t)P(\partial)f(t)\dd t
\end{equation}
with $f$ real and smooth of compact support there. Push this change to classes. Its integral against $\chi_\pi/d_\pi$, including the trivial representation, is bounded by
\[
                       C\max_{\xi}|\widehat f(\xi)| ,
\]
where one can take the frequencies of $A\chi_\pi$ with reversed signs. Indeed, integration by parts produces exactly $P(\xi)$ in absolute value, and~\eqref{symb} cancels it against $d_\pi$. We will use only perturbations bounded in absolute value by a constant times $A^2\dd t$. Multiply by a small fixed number before adding to Haar and divide the resulting measure by its total mass. A mass change $O(B)$ then contributes $O(B)\mu(C)$ to any test set $C$. The sign of the perturbation may be chosen either way.

\subsection{A family of maximal normals}

Take $m>0$ and $k$ incident facets with mutually disjoint maximal supports. Their normals are independent since evaluation on a coroot in one support singles out the corresponding normal. Use inward affine coordinates $x_i$ for these facets and complementary coordinates $z$ on their intersection. In a simple polytope there is a neighborhood of a relative interior point of this intersection where the only restrictions are $x_i>0$, up to endpoints. For the uniform assertion we can choose the offsets through any regular chart point and use a weight equal to one near the intersection.

Write $P_0(\partial_z)$ for the product of derivatives along vectors missed by all $k$ normals. We need a real smooth $\phi$, compactly supported on a small part of the intersection, for which
\begin{equation}\label{res}
               \int A(0,z)P_0(\partial_z)\phi(z)\dd z\ne0.
\end{equation}
Indeed restrict the exponential expansion of $A$ to that face. Frequencies coalescing on the tangent space have the same multiplier for $P_0$. Every multiplier is nonzero by Lemma~\ref{weyl} applied to the trivial character. As $A$ is nonzero in the chart, the resulting trigonometric polynomial is nonzero on some open subset. Integration by parts proves~\eqref{res}, also with the usual evaluation convention for a zero-dimensional face.

Choose $g\in C_c^\infty(\R)$ of integral zero, equal to $x^{m-1}$ near zero, by adjusting the integral away from zero. In~\eqref{derivpert} take
\begin{equation}\label{packetlower}
         f=2^{-mJ}\phi(z)
          \sum_{\substack{n_1+\cdots+n_k=J\\ n_i\ge n_*}}
                     \prod_{i=1}^k g(2^{n_i}x_i)
\end{equation}
with $n_*$ sufficiently large and fixed. The density relative to Haar is bounded uniformly in $J$. In fact a derivative assigned to $x_i$ can come only from its own $m$ factors. For $0\le a\le m$,
\[
   \sup_x\sum_{n\ge n_*}2^{-(m-a)n}|g^{(a)}(2^nx)|<\infty .
\]
For $a=m$ the support is an annulus, and otherwise the sum is geometric. Expanding the derivatives now gives the bound.

The Fourier transform of $f$ is $O(2^{-(m+1)J})$ uniformly. To see this, the change of variables costs $2^{-J}$, and $\sup_u\sum_{n\in\Z}|\widehat g(2^{-n}u)|<\infty$ by the zero integral and rapid decay. This estimate in the independent dual coordinates even permits removal of the constraint on the sum of the $n_i$ after extracting the common factor.

In the integral over $x_i>0$ the term with $m$ derivatives in each $x_i$ contributes, for each multi-index,
\[
  c\,2^{-J}\int A(0,z)P_0(\partial_z)\phi(z)\dd z
                         +O(2^{-J-n_*}),
\]
where $c\ne0$ contains the Jacobian, the nonzero evaluations on the normals and the factors $-g^{(m-1)}(0)$. Replacing $A(x,z)$ by $A(0,z)$ costs the indicated error. Every other assignment of derivatives loses a factor at most $2^{-n_*}$. The main terms have the same sign. There are $\asymp J^{k-1}$ terms. Choosing $2^{-(m+1)J}$ a sufficiently small constant multiple of $B$, up to a factor $2^{m+1}$, proves the lower bound. If testing the lift in a single regular chart, averaging over its finite fiber introduces just a fixed factor. The estimates first proved for small $B$ extend over the remaining bounded range by monotonicity.

If $m=0$, take $k$ independent central coordinates $x_i$ and use a complement such that $A$ is independent of $x$. In the same neighborhood use a perturbation of the torus density with respect to $\dd t$ given by
\[
      A(t)\phi(z)
       \sum_{\substack{n_i\ge n_*\\ \sum n_i\le J}}
              2^{\sum n_i-J}\prod_{i=1}^k g(2^{n_i}x_i),
\]
with $\phi$ chosen so $\int A\phi\ne0$ and $g$ an odd bump supported away from zero with nonzero integral over the positive half-line. Take the two support intervals so that distinct dyadic dilates are disjoint. The density is bounded relative to Haar. The moment bound $O(2^{-J})$ follows by the same geometric Fourier sum and $d_\pi\ge1$. Each term gives the same nonzero multiple of $2^{-J}$ on the orthant, and there are $\asymp J^k$ terms. This proves the asserted logarithm.

\subsection{A finite frequency obstruction}\label{waves}

We give a local argument also used for balls. On a regular part of a facet put a smooth nonnegative cutoff $\psi$ supported near the facet and positive on part of it. Let $u$ be signed distance to its plane, positive inside. Multiply the lifted Haar density there by $1+c\psi\sin(Ru)$, with $R=C(M+1)$, subject to one correction. Subtract from $\psi\sin(Ru)$ its torus Fourier projection onto frequencies of norm at most $C_1(M+1)$, taking $C_1$ large enough to include the supports of $A^2\chi_\pi$ for $N_\pi\le M$. The correction is $O_J(R^{-J})$ uniformly for every $J$ by integration by parts, for $C$ sufficiently large compared with $C_1$. Thus all the required moments, including mass, are exact. The integral on the positive side is a nonzero constant times $R^{-1}$ plus $O(R^{-2})$ by integration in the normal coordinate. This proves the $M^{-1}$ lower bound in Theorem~\ref{flat}.

\subsection{Eigenangles and permutations}\label{angles}

In type $C_g$ use $g$ torus angles modulo $2\pi$. For a coordinate normal the coroot directions it sees are
\[
                      e_i,\qquad e_i+e_j,\quad e_i-e_j\quad(j\ne i)
\]
up to signs. Thus $m=2g-1$. Two different coordinates see a common direction, so $k=1$. In type $A_{n-1}$ use the sum-zero hyperplane. A coordinate sees $e_i-e_j$ for $j\ne i$, giving $m=n-1$ and again $k=1$. For $n=2$ combine parallel restrictions.

Taking ordered eigenangles introduces no new directions. For example, an upper bound on the $j$th smallest angle is a lower bound on the number of angles in an initial interval. Such a count is a Boolean condition on coordinate strips. Folding a symplectic angle to $[0,\pi]$ requires just a union of two arcs. Work in finitely many patches and split arcs at period cuts as necessary. Theorem~\ref{flat} gives the uniform upper bounds in Theorem~\ref{classical}. For the lower bound choose a regular tuple with distinct angles away from the cuts and put one interval endpoint through it. The local construction applies with one active face. The other intervals can be taken sufficiently large. This completes the proof.

\section{The best choice of linear coordinates}\label{best}

The power in Theorem~\ref{flat} can change under rotation of a box. We determine its best value over all linear coordinate systems in a local chart. This optimization concerns full systems of local linear coordinates. The $\SU(n)$ angle list in Theorem~\ref{classical} has a redundant coordinate and attains the same power as an optimal basis.

For a simple factor $J$ with positive roots $\Phi^+$ and return automorphism $\kappa$, let $\mathcal I$ be its simple nodes. Write $\Phi^+_I$ for the positive roots of the subsystem on $I$. Set
\begin{equation}\label{delete}
 m(J,\kappa)=|\Phi^+|-\max_{O}|\Phi^+_{\mathcal I\setminus O}|,
\end{equation}
where $O$ runs over single orbits of $\kappa$ on the nodes.

\begin{theorem}\label{bestthm}
If $h>0$, the smallest possible $m$ among spanning lists of normals is $m_*=\max_c l_c\,m(H_c,\kappa_c)$. At that value of $m$ the least $k$ equals the number of cycles attaining the maximum. One basis attains both values. In particular the optimal order of the worst discrepancy of coordinate boxes under~\eqref{test}, for a fixed coordinate choice and $M=\infty$, follows from~\eqref{rates} with these parameters.
\end{theorem}

\begin{proof}
On a cycle, move any nonzero invariant form into the dominant chamber by the fixed Weyl group. Its evaluations on positive coroots are nonnegative. The zero evaluations are precisely the subsystem on the zero simple nodes. At least one orbit of nodes must be removed, and a sum of fundamental weights on one orbit realizes each single deletion. Each direction counts $l_c$ times. The fixed Weyl group acts irreducibly on the invariant space, by irreducibility of the folded root system. Hence the orbit of a minimizing direction contains a basis.

Two nonzero invariant forms on one simple factor see a common coroot. In fact the span of the coroots seen by the first form is invariant under every root reflection. A reflection in a missed coroot permutes the seen ones, and a reflection in a seen coroot preserves their span. Irreducibility gives the assertion. Thus taking the above bases separately and adjoining a basis on the center gives the claimed pair. Conversely every spanning list must detect each maximizing cycle. If $m=m_*$, a normal detecting such a cycle has already used its entire allowance there. The resulting supports for distinct maximizing cycles are disjoint. For the lower bound one can place the corresponding faces at one corner of a sufficiently small coordinate box in a regular chart.
\end{proof}

For convenience the single-cycle values before multiplication by $l_c$ are
\[
\begin{array}{c|rrrrrrrrr}
 J&A_j&B_j&C_j&D_j&G_2&F_4&E_6&E_7&E_8\\ \hline
 m(J,1)& j&2j-1&2j-1&2j-2&5&15&16&27&57 .
\end{array}
\]
Here $D_j$ starts at $j=4$. For the diagram involution of $A_{n-1}$, deleting nodes $i,n-i$ gives $i(2n-3i)$ seen roots, including the one-node case $2i=n$. Take the minimum at $i=1$ and $i=\lfloor n/2\rfloor$ by concavity. The involutions of $D_j,E_6$ give $2j-2,21$ and triality of $D_4$ gives $9$.

For the ordinary classical rows, deletion at $i$ in $A_j$ leaves $A_{i-1}$ and $A_{j-i}$. In $B_j,C_j$ it leaves $A_{i-1}$ and the corresponding type of rank $j-i$. The counts are maximized at an endpoint. In $D_j$ take $A_{i-1}$ and $D_{j-i}$ along the chain, counting $D_2$ as two copies of $A_1$, or $A_{j-1}$ at the fork tips. The maximum is $(j-1)(j-2)$, also realized at the fixed end for a diagram involution. In the exceptional rows the largest remaining counts are $1,9,20,36,63$. For the $E_6$ involution the largest remaining system is $A_5$, and for triality the three outer nodes give $A_1^3$ after deleting the center. The accompanying program checks the counts directly by root reflections.

\section{Balls and walls}\label{roundupper}

Let $\mathcal U\subset\mathbb T$ be the union of the balls about the distinct members of $\calF t$ of radius $r$. Use $S,V,L,D$ from~\eqref{scales}, with the orbit roots on the chosen component. The comparison constants below are uniform over all centers, including centers tending to singular orbits at unrelated rates.

\begin{lemma}\label{volume}
One has $\mu(U)\asymp V$. For $0<w\le r$ the lifted Haar measure of the $w$-neighborhood of $\partial\mathcal U$ is $O(Vw/r)$. For $w\ge r$ it is $O(V(1+w/r)^{s+2h'})$, where $h'$ is the number of factors of $A$.
\end{lemma}

\begin{proof}
On an enlarged ball of radius $2r$ the product $|A|$ is at most $CS$. On the original ball remove, for each root, the points within $cr$ of a zero hyperplane of its sine. For small fixed $c$ this removes at most half the volume. Where a factor is already larger than a sufficiently large multiple of $r$ at the center it keeps a comparable size throughout. Thus $|A|\gg S$ on the remaining part. The boundary lies in a bounded union of spheres. Each $w$-shell for $w\le r$ has volume $O(r^{s-1}w)$. For $w\ge r$ use the volume bound $O(w^s)$ and allow each sine factor to grow by $O(1+w/r)$.
\end{proof}

\subsection{Spectral approximations to the ball}

For $N\ge 1/r$, put $E_N(z)=(1+N\dist(z,\partial\mathcal U))^{-j}$ with $j$ a sufficiently large fixed integer. Use~\eqref{kernel} to form
\[
         F_N^\pm=K_N*\one_{\mathcal U}\ \pm C K_N*E_N .
\]
These are upper and lower brackets, since the error in the first term is $O(E_N)$ by the kernel tail and $K_N*E_N\gg E_N$ by the local lower bound. The latter convolution is also $O(E_N)$ by rapid decay and the triangle inequality. Lemma~\ref{volume} and dyadic summation show that
\begin{equation}\label{ballapprox}
  \int |F_N^\pm-\one_{\mathcal U}| A^2\dd t\ll V/(Nr),\qquad
  \|A(F_N^\pm-\one_{\mathcal U})\|_2\ll \sqrt{V/(Nr)} .
\end{equation}

At the initial resolution $N=1/r$, \eqref{ltwo} gives cost $O(\sqrt V\, r^{-D/2})=O(V/L)$. To double the resolution from $N$ to $2N$, take the difference of the two brackets with the same sign. By~\eqref{ballapprox} and~\eqref{ltwo} this costs
\[
                   O\left(\frac VL(Nr)^{(D-1)/2}\right).
\]
All the costs here are sums of $d_\pi$ times absolute character coefficients. The estimates on the $L^2$ norms of the differences will also be used directly below. For dyadic $Nr=Z$ with $CN\le M$ the relative error under~\eqref{test} is at most a constant times
\begin{equation}\label{balance}
        Z^{-1}+\frac BL
        \begin{cases}
           Z^{(D-1)/2}&D>1,\\
           \log(2Z)&D=1 .
        \end{cases}
\end{equation}
For $B\le L$ choose $Z$ comparable to the smaller of $cMr$ and $(L/B)^{2/(D+1)}$ when $Mr$ is sufficiently large. This proves the desired upper estimate there.

For the bounded range $1\le Mr\le C_2$ in the absolute estimate, if $M$ is large, majorize by the initial bracket for a ball of radius $C_3 r$, with $C_3$ fixed large enough and with the original maximal radius $r_0$ chosen accordingly. The new $V$ and $L$ are comparable to the original ones. For bounded $M$ in this range, $r$ is bounded away from zero. For a deficit the trivial upper bound one covers all remaining cases.

\subsection{A regular part of the outer boundary}

The lower bound must allow several centers to coalesce. We need a patch of a single sphere that survives all the other balls and on which division by $A$ is harmless.

\begin{lemma}\label{cap}
For all sufficiently small $r$ one can choose a center $c\in\calF t$ and a spherical cap of directions of fixed positive aperture such that on
\[
                    z=c+rR\omega,\qquad |R-1|<c_1
\]
with $\omega$ in the cap, membership in $\mathcal U$ is given by $R<1$ up to the boundary convention. One has $|A(z)|\asymp S$, all $|\langle v_j,\omega\rangle|\gg1$, and $A(c+rR\omega)/S$ has bounded derivatives of every fixed order on the patch. In dimension one use a single direction on the zero-sphere.
\end{lemma}

\begin{proof}
Join centers of distance at most $4r$. Choose one connected component and lift it to a Euclidean ball of radius $4|\calF|r$ in the covering space. Take a direction with absolute scalar product bounded below by a positive constant with each normalized $v_j$ and each normalized nonzero difference of two lifted centers in the component. Such a direction exists by deleting a bounded number of thin equatorial bands. For each center and root also avoid
\[
                 |1-\ee^{i\beta(c+r\omega)}|<\eta r .
\]
For $s\ge2$ the excluded spherical measure for one such test is $O(\sqrt\eta)$ uniformly, by projecting sphere measure onto a line. The occupied range meets at most one relevant zero period for small $r$. Choose the constants so that a smaller cap with all these properties remains, even for $|R-1|<c_1$ in the root tests. Take $c$ with maximal projection in the chosen direction. It remains maximal throughout the cap. The squared distance to each competing center in the component is at least $r^2R^2$, and other components are out of range. This proves the geometric assertions in rank at least two.

If $s=1$ and roots are present, the orbit root system has rank one. The reflection in each zero of the denominator preserves the set of centers. At the rightmost center of a lifted component, there cannot be a zero strictly to its right at distance at most $3r/2$, since reflection would give another center of the same component farther right. Take the outward direction. If there are no roots use the same endpoint without a reflection. In every rank, the lower bound on each small factor, the bounded variation of the other factors, and differentiation of the rescaled sines prove the estimates for $A$.
\end{proof}

\section{Attaining the ball estimates}\label{roundlower}

\subsection{A differentiated spherical layer}

Assume first $D>1$. Use the patch of Lemma~\ref{cap} and let $v$ be the unit direction at its center. Take a smooth nonnegative angular cutoff $a$ of integral bounded below, supported in a smaller cap, with all fixed derivatives bounded. Set $l=\lceil(s-1)/2\rceil$, so $h+l\ge1$. Choose a real smooth $\psi$ supported in $(-1,1)$ with $\psi^{(h+l-1)}(0)\ne0$. For $0<\tau<c_1$ write $w=r\tau$ and
\[
      b(c+rR\omega)=a(\omega)\psi((R-1)/\tau).
\]
Use the perturbation
\begin{equation}\label{patch}
             S A\, w^{h+l} P(\partial)\partial_v^l b\dd t .
\end{equation}
Its density is $O(A^2)$. On $R<1$ its integral has magnitude $\asymp V\tau$ for sufficiently small $\tau$. In fact after the scaling by $w^{h+l}$ the leading term of the derivatives is
\[
 a(\omega)\,\langle v,\omega\rangle^l
      \prod_j\langle v_j,\omega\rangle\,
         \psi^{(h+l)}((R-1)/\tau).
\]
All other terms are $O(\tau)$, since a derivative missing the radial profile costs at most $O(1/r)$ instead of $O(1/w)$. The angular factors and $A$ have fixed signs on the cap. Replacing $R^{s-1} A(c+rR\omega)$ by its value at $R=1$ before integrating in $R$ costs $O(V\tau^2)$, proving the assertion.

For each fixed $J$,
\begin{equation}\label{shelltransform}
 |\widehat b(\xi)|\ll_J r^s\tau
        (1+r|\xi|)^{-(s-1)/2}(1+w|\xi|)^{-J}.
\end{equation}
Indeed apply $(1-w^2\Delta_E)^j$ to $b$, where $\Delta_E$ is the flat Laplacian with nonpositive spectrum and $2j\ge J$. The angular derivatives of the resulting function are uniformly bounded on each sphere. The Fourier decay of smooth surface densities on a sphere \cite[Chapter VIII]{Stein}, followed by direct radial integration on the layer, gives the estimate after division by $(1+w^2|\xi|^2)^j$. In rank one the angular estimate is just boundedness.

By Lemma~\ref{weyl}, integrating~\eqref{patch} against any normalized character cancels the $h$ linear factors, leaving at most
\[
 C S w^h r^s \tau
 (w|\xi|)^l(1+r|\xi|)^{-(s-1)/2}(1+w|\xi|)^{-J}
                \ll L\tau^{(D+1)/2}
\]
per frequency. The last inequality uses $l\ge(s-1)/2$. This bound also controls the mass change. After normalization the correction on $U$ is $O(VL\tau^{(D+1)/2})$. Take $\tau=c\min(1,(B/L)^{2/(D+1)})$ with $c$ small. Choosing the sign and a sufficiently small constant multiplier proves the noise term in~\eqref{loss}.

For $D=1$, one has $s=1,h=0$, $A=1$, and $L=r$. At the outer endpoint use disjoint annuli on the line at dyadic widths $w$ between $B$ and $c_1r/2$, each carrying density $(B/w)g(u/w)$ with $u$ signed distance and with the odd bump from Section~\ref{flatlower}. Each contributes a constant times $B$ on the inside, and their total Fourier transform is bounded by $CB$. This proves the logarithm when $B/r$ is small. For larger ratios use monotonicity.

\subsection{Unobserved frequencies}

In the scaled cap use a smooth nonnegative cutoff $a_0((z-c)/r)$, positive on part of $R=1$, and multiply it by $\sin(K(1-R))$, where $K=C(1+Mr)$. As in Section~\ref{waves}, remove its Fourier projection through frequency $C_1(1+M)$. For clarity, a coefficient removed here is $O_J(r^s K^{-J})$ for every $J$, since on scaling, the gradient of each of the two phases has length at least $K/2$ when $C$ is large. There are $O((1+M)^s)$ such coefficients. Thus the correction is $O_J(K^{s-J})$ in supremum norm. Against $A^2\dd t$ on $\mathcal U$ it costs $O_J(V K^{s-J})$. Radial integration by parts twice gives a leading integral of magnitude $\asymp V/K$, with error $O(V/K^2)$ by Lemma~\ref{cap}. This proves the remaining lower bound, with all tested moments exact. Taking the larger of the two lower bounds gives~\eqref{loss}.

\subsection{Exact holes}

We prove the two assertions of zero mass. First take a translated grid of order $n=\lceil C(1+M)\rceil$ in each coordinate of a lattice basis of $\mathbb T$. Uniform grid averages integrate $A^2$ and all $A^2\chi_\pi$ with $N_\pi\le M$ exactly by finite Fourier orthogonality. Weight the grid by $c_0A^2$, leaving the other component classes unchanged. The expected number of grid points in $\mathcal U$ under a uniform translation is $O((nr)^s)$, less than one if $Mr$ is sufficiently small. Some translate misses $\mathcal U$.

For the other assertion one has to control all frequencies at once while removing the entire union of balls. Let $T_bf(z)=f(z-b)$. For each $j$ use the average
\[
          D_j=J^{-1}\sum_{l=1}^J T_{b_{jl}},\qquad
          b_{jl}=r\,a_{jl}\frac{v_j}{|v_j|}.
\]
We shall choose positive constants $a_{jl}$ bounded in terms of the group and $J$, allowing dependence on $t,r$ within these bounds. For every sum $b$ obtained by choosing at most one translation per $j$, including the empty sum, we require
\begin{enumerate}
\item the sets $\mathcal U+b$ for distinct choices are pairwise disjoint,
\item $|A(z+b)|\ge c_*|A(z)|$ for every $z\in\mathcal U$, with $c_*$ independent of $J$.
\end{enumerate}

Here are details of the choice. Let $\gamma>0$ be a lower bound for the nonzero absolute values of the root evaluations on the finitely many unit translation directions, taking $\gamma\le1$. Let $Q$ be a constant larger than $100(1+\max_\beta|\beta|)/\gamma$, taking the maximum to be zero for an empty root list. Start above $Q$ and choose successive $a_{jl}$ increasing by factors at least $Q$. Keep each $r a_{jl}$ outside the multiplicative interval $[d/Q,Qd]$ for every nonzero distance $d$ between two centers and every nonzero distance of $\beta(c)$ to $2\pi\Z$ at a center $c$. There are boundedly many forbidden intervals on a logarithmic scale. For instance, trying consecutive powers of $Q^3$ skips at most one candidate per interval in the whole selection. The resulting lengths are bounded multiples of $r$. Take $r_0$ so small that even their total length is within an injectivity neighborhood and all the root displacements are smaller than $\pi/4$.

For two distinct choices the largest differing translation dominates the difference of their sums. Its length is either much smaller or much larger than each nonzero center separation. The translated centers are therefore more than $2r$ apart. For a root that sees some selected translation, use the largest one it sees, of length $a r$. Its evaluation dominates the sum of all smaller ones, and has magnitude at least $\gamma a r$. If the original distance at the center exceeds $Q a r$, the distance to a zero period decreases by at most a fixed fraction. If the original distance is less than $a r/Q$, then the new distance is at least $\gamma a r/2$ after allowing for the radius of the ball. Roots seeing no displacement are unchanged. Comparison of the sine with distance to a period proves the second requirement with a fixed $c_*>0$. This construction chooses $J$ only after fixing $c_*$.

In the original torus measure replace $c_0 A^2$ by
\begin{equation}\label{void}
       c_0\left(A^2-A\prod_{j=1}^h(1-D_j)(A\one_{\mathcal U})\right).
\end{equation}
On $\mathcal U$ this vanishes. On each of the disjoint translated sets the relative change is at most $1/(Jc_*)$. Take $J>2/c_*$. This also works for $h=0$ by direct deletion. At any frequency $\xi$,
\[
          \left|\prod_{j=1}^h(1-\widehat D_j(\xi))\right|
                           \ll r^h |P(\xi)|.
\]
Here $\widehat D_j$ denotes the translation multiplier. Also $\int_{\mathcal U}|A|\dd t\ll r^s S$. Consequently every normalized moment changes by $O(r^{s+h}S)=O(L)$, including total mass. Push forward and normalize. Decreasing $r_0$ if necessary keeps the total mass bounded below. This proves the empty-ball assertion and completes Theorem~\ref{round}.

\section{A single coupling with local resolution}\label{coupling}

The empty ball threshold describes the best possible displacement at every position, even when the same assignment must serve all positions. We give the result on a conjugacy class of components $\mathcal O$ as in Section~\ref{torus}. This avoids a change of component forced by a small mass error on a finite quotient. Use the quotient metric of $\mathbb T/\calF$. Write
\[
      h'=\#\{\beta>0\},\qquad d_0=s+2h',\qquad
      H_B=B^{1/(s+h+h')}.
\]
Thus $d_0\le D$. Define $R_B(t)$ by $L(t,R_B(t))=B$, using the increasing formula in~\eqref{scales}. It is continuous, descends to the quotient, and is at most $H_B$. In the following two sections $s>0$, $D>2$ and $B$ is sufficiently small.

\begin{theorem}\label{trans}
Condition $\mu$ and a law satisfying~\eqref{test} through $M$ on $\mathcal O$, and take their images on the space of classes. There is a coupling $(x,y)$ of these two images whose distance $Z$ satisfies both
\begin{align}
  Z &\le C\big(M^{-1}+\min(R_B(x),R_B(y))\big)
                      \qquad\text{almost surely},\label{localZ}\\
  \Pr\{Z>C/M+a\}&\le C B^2 a^{-D}\qquad (a>0).\label{weakZ}
\end{align}
For each prescribed center $t$ there is an admissible law for which every coupling requires displacement $\gg M^{-1}+R_B(t)$ on a neighborhood of $t$ of positive Haar measure. For $1\le p\le\infty$ the supremum over admissible laws of the Wasserstein distance $W_p$ between these images is of order
\begin{equation}\label{wp}
 \frac1M+
 \begin{cases}
   B^{2/D}, &p<D,\\
   B^{2/D}\log^{1/D}(2/B),&p=D,\\
   H_B^{1+d_0/p},&p>D .
 \end{cases}
\end{equation}
\end{theorem}

Here $W_p$ is the infimum of $\|Z\|_p$ over couplings. For instance, on the component interchanging two copies of $\SU(2)$, the radius with all tests is of order $B^{1/3}$ in the interior and $B^{1/4}$ at an endpoint. The critical index in~\eqref{wp} is $5$.

The global rates for connected groups with all tests, including the critical logarithm and the weak tail, are due to omoriray \cite[Sections 3 and 4]{Om}. We use the dilation flow of that paper. The new estimates needed here track the position along a path and retain the local gain when the moment information ends at $M$. We use the orbit group to distinguish the two dimensions $D$ and $d_0$ of a fixed component. For estimates by local distribution functions in rank one see also \cite{OH}.

\subsection{Local estimates on the orbit group}

Let $K$ be the product of the central torus in~\eqref{tor} and the simply connected orbit groups used there. Its maximal torus is $\mathbb T$, its dimension is $d_0$, and its Weyl group is contained in $\calF$. Equip $K$ with a bi-invariant metric inducing the chosen Weyl invariant one. Projection to $\mathbb T/\calF$ is distance nonincreasing. Indeed the distance between two conjugacy orbits is realized on the maximal torus. A minimizing geodesic from one orbit to the other starts in a normal direction, which after left translation commutes with the starting element. Both therefore lie in a common maximal torus, using conjugacy of maximal tori in the identity component of the centralizer. This proves the assertion, including singular orbits.

The mass of $\mathcal O$ is $\mu(\mathcal O)+O(B)$ by the finite quotient. Lift the conditional law uniformly to $\mathbb T$ and average by conjugation in $K$, obtaining a central probability $\lambda$. Conditional Haar gives Haar probability $\dd x$ on $K$. For a nontrivial irreducible character $\chi_\omega$ of $K$ of highest weight $\omega$ we have
\begin{equation}\label{liftmom}
       |\langle\lambda,\chi_\omega\rangle|
              \ll B(1+|\omega|)^h\qquad (|\omega|\le cM)
\end{equation}
for $M$ large. In fact $A\chi_\omega$ has a bounded number of frequencies of size $O(1+|\omega|)$ with bounded coefficients. Apply~\eqref{lone} to $\chi_\omega$ on $\mathbb T$ and use its zero Haar mean on $K$. Constants handle bounded $M$ in the theorem.

We use $S,V,L,R_B$ also on $K$, by projecting to the torus. For $0<a\le b\le 1$ and $\dist(x,y)\le Cb$,
\begin{equation}\label{compare}
 S(y,b)\asymp_C S(x,b),\qquad
 S(y,a)^{-1}\ll_C (b/a)^{h'} S(x,b)^{-1}.
\end{equation}
This follows from the Lipschitz factors in $S$ after choosing nearby lifts. For $N\ge1$ we have
\begin{equation}\label{localchi}
             |\chi_\omega(x)|\ll S(x,1/N)^{-1}
                                \qquad (|\omega|\le 2N).
\end{equation}
To see this, the Weyl numerator has derivatives of order $j$ bounded by $O_j(N^j)$ and vanishes on each affine root wall. Divide first by the factors whose walls are within $1/N$, in a local chart rescaled by $N$. Each rescaled affine linear division costs one derivative by integration along the perpendicular segment to the wall. The quotient still vanishes on every remaining wall by continuity from points off the wall just divided out. The hyperplanes are distinct since the root system is reduced. The finitely many successive segments stay in a ball of bounded rescaled radius, enlarging at each step by a bounded factor. Each small sine therefore costs $O(N)$, since its ratio to the affine defining function is a smooth unit there. The other factors can be divided out at the point. Bounded $N$ follows by compactness.

Let $k_a$ be a smooth kernel on $K$, supported within distance $a$ of $1$, with derivatives of order $j$ bounded by $C_j a^{-d_0-j}$. We use $a$ up to a fixed small $a_0$. The kernel need not be central. Suppose a central signed or complex measure $\eta$ has character coefficients of size $O(B(1+|\omega|)^h)$ at all weights, including zero. Then
\begin{equation}\label{smooth}
       |\eta*k_a(x)|\ll B/L(x,a),\qquad
       \|\eta*k_a\|_{L^2(K)}\ll B a^{-D/2}.
\end{equation}
These bounds also hold for finite character sums with any coefficients subject to the same bounds. Decompose the input into shells $1+|\omega|\asymp N$ for dyadic $N$. There are $O(N^s)$ weights in a shell. By~\eqref{localchi} its absolute value within $a$ of $x$ and its global $L^2$ norm are bounded respectively by
\[
  C B N^{s+h}\frac{\max(1,Na)^{h'}}{S(x,a)},\qquad
  C B N^{D/2}.
\]
Use~\eqref{compare} and character orthogonality here. For $Na>1$ divide the input coefficients by the $j$th powers of their positive Casimir eigenvalues, of order $N^{2j}$, and apply the $j$th power of the positive Laplacian to $k_a$. Bi-invariance permits this transfer in convolution. The $L^1$ norm of the differentiated kernel is $O_j(a^{-2j})$, giving any required power of $(Na)^{-1}$. Summation proves~\eqref{smooth}. The same proof permits an additional factor $1+\log(2+|\omega|)/\log(2X)$ in the hypothesis whenever $a\ge X^{-C_1}$ for fixed $C_1$, since a factor $O_{C_1}(1+\log(2+Na))$ is harmless.

\subsection{Truncation with positive kernels}

For $0<a\le a_0$ with $a\ge C_0/M$ we claim, for the actual $\lambda$ in~\eqref{liftmom},
\begin{align}
 |(\lambda-\dd x)*k_a(x)|&\ll (Ma)^{-2}+B/L(x,a),\label{tru1}\\
 |(\lambda-\dd x)*k_a(x)|&\le C(Ma)^{-2}+e_a(x),\qquad
     \|e_a\|_2\ll B a^{-D/2}.\label{tru2}
\end{align}
For $M=\infty$ these follow directly from~\eqref{smooth}. We now take $M<\infty$. The truncation term will give an integrable uniform error in speed.

Take a faithful finite dimensional unitary representation $\tau$ of $K$ and set $\cos\theta(x)=\Re\tr(\tau(x))/\dim\tau$ with $0\le\theta\le\pi$. Thus $\theta(x)\asymp\dist(x,1)$ by injectivity and the quadratic term at the identity. Normalize
\[
          \left(\frac{\sin(N\theta/2)}{\sin(\theta/2)}\right)^{2l}
\]
to have integral one, calling it $Q_N$, where $N$ is an integer and $l$ is fixed and sufficiently large. This is a central symmetric probability kernel. Its frequencies are $O_l(N)$, since it is a polynomial in $\cos\theta$ of degree at most $l(N-1)$ and weights in tensor products add. Its integral before normalization is comparable to $N^{2l-d_0}$ by volume in the identity chart. Hence
\[
 Q_N(x)\ll N^{d_0}(1+N\dist(x,1))^{-2l},\qquad
 Q_N(x)\gg N^{d_0}\quad(\dist(x,1)\le c/N).
\]
For $a\le u\le a_0$ choose $N_u\asymp1/u$ with sufficiently small constant, reducing $a_0$ if necessary. This gives
\begin{equation}\label{majorball}
  u^{-d_0}\lambda(B_K(x,u))\ll 1+|(\lambda-\dd x)*Q_{N_u}(x)|.
\end{equation}
The last absolute value is $\ll B/L(x,u)$ and has norm $\ll Bu^{-D/2}$ by the shell estimates through $O(1/u)$, since central convolution by a probability acts by multipliers of modulus at most one. We take $C_0$ large enough to stay within~\eqref{liftmom}. For $u>a_0$ the left hand side is bounded by a constant.

Now use $N\asymp M$ with sufficiently small constant. The measure $(\lambda-\dd x)*Q_N$ satisfies the all-frequency hypothesis of~\eqref{smooth}. For any fixed $J>d_0+2$, taking $2l$ sufficiently large,
\begin{equation}\label{KT}
 |k_a(z)-Q_N*k_a(z)|\ll_J
        (Ma)^{-2}a^{-d_0}(1+\dist(z,1)/a)^{-J}.
\end{equation}
Within $2a$ of $1$, Taylor expansion along geodesics cancels the linear term by symmetry and uses the second moment $O(N^{-2})$. One can pair $w,w^{-1}$ using opposite shortest logarithms. Outside $2a$, use the decay of $Q_N$ at distance at least $\dist(z,1)/2$ and $\|k_a\|_1\ll1$. The kernel difference has mean zero. Convolve it with $\lambda$, summing~\eqref{majorball} on radii $2^j a$ with weights $O(2^{-j(J-d_0)})$. Since $L(x,u)$ is increasing, this proves~\eqref{tru1} and~\eqref{tru2} after adding the band-limited part. We can take $e_a=(|(\lambda-\dd x)*k_a|-C(Ma)^{-2})_+$, so the estimates apply measurably in a smooth family.

\section{Endpoint control and optimality}\label{endpoint}

\subsection{Velocity along the flow}

We recall the construction of \cite[Section 3]{Om}. Push a smooth radial probability density supported in the unit ball of the Lie algebra of $K$ forward by $Y\mapsto\exp(aY)$ for $0<a\le a_0$. Call the resulting Haar density $k_a$. For an orthonormal basis in left coordinates define $k_{a,i}(\exp(aY))=Y_i k_a(\exp(aY))$. All these kernels satisfy the hypotheses before~\eqref{smooth}, since the exponential chart has a smooth positive volume factor. The vector kernel has integral zero. Set
\[
 \rho_a=\lambda*k_a,\qquad J_{a,i}=\lambda*k_{a,i},\qquad
 \partial_a\rho_a+\operatorname{div}J_a=0,\qquad |J_a|\le\rho_a.
\]
The equation follows by differentiating a smooth test on $x\exp(aY)$. Mix $\lambda$ with an arbitrarily small fraction of Haar first, so that $v_a=J_a/\rho_a$ is smooth at positive times. All estimates are uniform in this fraction.

At $a_0$ the density differs from one by $O(B+M^{-2})$ uniformly by~\eqref{tru1}. Start at Haar and interpolate linearly to $\rho_{a_0}$. Solve $\operatorname{div}J=1-\rho_{a_0}$ by the gradient of a mean-zero Poisson solution. Then $\|J\|_\infty\ll\|1-\rho_{a_0}\|_\infty$, by the elliptic $W^{2,q}$ estimate with $q>d_0$ and Sobolev embedding. The interpolation stays above $1/2$ for small $B$ and large $M$. Dividing the flux by this density gives an initial flow of total length $O(B+M^{-2})$.

Run $v_a$ backwards from $a_0$ to zero. Uniqueness for smooth flows on compact positive time intervals gives law $\rho_a\dd x$ at radius $a$. Since speed is at most one, each path has a limit $y$ at zero with the mixed law, and its position $z_a$ obeys $\dist(z_a,y)\le a$. Thus $L(z_a,a)\asymp L(y,a)$. For
\[
                 a\ge A_0=C_2(M^{-1}+R_B(y))
\]
the right hand side of~\eqref{tru1} is small for both the density error and the flux when $C_2$ is sufficiently large. Here $L(y,a)/L(y,R_B(y))\ge (a/R_B(y))^{s+h}$. Consequently the length in this range is at most
\[
   C\int_{A_0}^{a_0}
       \left((Ma)^{-2}+(R_B(y)/a)^{s+h}\right)\dd a
       \ll M^{-1}+R_B(y)
\]
when $A_0<a_0$, using $s+h>1$. The rest of the path costs at most $A_0$. The initial flow has this bound as well, since $R_B(y)\gg B^{1/(s+h)}$. If $R_B(y)\ge M^{-1}$,~\eqref{compare} at scale $R_B(y)$ now gives $R_B(x)\asymp R_B(y)$ for the starting point $x$. Otherwise $Z\ll M^{-1}$. This proves~\eqref{localZ} after projection.

We give the tail argument in a form also used for primes. Suppose
\begin{equation}\label{errors}
   |\rho_a-1|+|J_a|\le b_a+e_a,\qquad
        0\le b_a\le1/4,\qquad \|e_a\|_2\le E_a
\end{equation}
with $b_a$ constant in space. Then
\begin{equation}\label{flux}
        \|(|v_a|-2b_a)_+\|_{L^2(\rho_a\dd x)}\ll E_a.
\end{equation}
On $\rho_a\ge1/2$ bound the squared integrand times $\rho_a$ by $e_a^2/\rho_a$. On the complementary set use speed at most one and $e_a\ge1/4$. For~\eqref{tru2} take $b_a=C(Ma)^{-2}$ and $E_a=CBa^{-D/2}$, increasing $C_0$ so that $b_a\le1/4$ for $a\ge C_0/M$.

For $0<u<a_0$ stop the integration at $v=\max(u,C_0/M)$, with $M$ large enough that $v<a_0$. By the triangle inequality in $L^2$ on the path space, the total distance is bounded by $u+C/M$ plus an error of $L^2$ norm at most
\[
           C B+C B\int_v^{a_0}a^{-D/2}\dd a
                        \ll B u^{1-D/2}.
\]
This absorbs the initial flow and uses $D>2$. Chebyshev's inequality at level $u$ gives~\eqref{weakZ}, after rescaling. Large levels follow by~\eqref{localZ} for small $B$ after enlarging the constant of $M^{-1}$. Take a weak subsequential limit of the projected endpoint couplings as the added Haar fraction tends to zero. Both estimates pass to this single limit by the open-set inequality, since the local radius is continuous.

To obtain the upper bound in~\eqref{wp} use the positive part of $Z-C/M$ with $C$ large enough. It is $O(H_B)$, with tail bounded by $\min(1,C B^2u^{-D})$. Integrate $pu^{p-1}$ times this bound, splitting at $B^{2/D}$, and use $B^2=H_B^{D+d_0}$. For $p=\infty$ use the support bound directly.

\subsection{Obstructions to lower cost}

At $t$ apply the exact holes of Section~\ref{roundlower} with radius $c\max(M^{-1},R_B(t))$, using $L(t,cR_B(t))\le c^{s+h}B$. Points of the inner half ball must travel at least half the radius. At $t=0$ the Haar mass of this smaller ball is comparable to the radius to the power $d_0$. This gives the $H_B$ term for $p>D$. To see the term $M^{-1}$ for all $p$, use the corrected plane wave from Section~\ref{waves} in a regular patch. The test $\psi\sin(Ru)/R$, transported to classes in that patch and extended by zero, has bounded Lipschitz norm. Its integral changes by $\gg1/R$ since the weighted integral of $\psi^2\sin^2(Ru)$ tends to a positive limit. Thus even mean distance costs $\gg M^{-1}$.

For $1\le p\le D$ we build oscillations in disjoint regular patches as in the lower bound strategy of \cite[Section 4]{Om}. We include the construction to account for the multiplicities of the original coroots on the smaller torus. For geometric scales $a$ in the range
\begin{equation}\label{range}
 C B^{2/D}\le a\le c B^{2/(D+s)},\qquad
                l_a=(B^2a^{-D})^{1/s},
\end{equation}
with successive ratio two, choose disjoint cubes of sides $l_a$ centered at $z_a$ in one regular injective chart. This is possible since the lengths decrease geometrically and their sum is small for large $C$. The ratio $l_a/a$ is uniformly large by the choice of $c$.

Fix a unit vector $u$, a nonzero real smooth bump $\psi$ supported in the unit cube centered at zero, and a real quadratic $\Phi$ with Hessian the identity. Choose its linear part so that $\nabla\Phi$ has projections bounded away from zero on $u$ and all $v_j$ throughout the cube. Set
\[
      b_a(z)=\psi((z-z_a)/l_a)
                  \cos\big((l_a/a)\Phi((z-z_a)/l_a)\big).
\]
Use~\eqref{derivpert} with $f=\sum_a a^{h+1}\partial_u b_a$. The resulting additive density on one cube, relative to $\dd t$, is
\[
                w_a=A a^{h+1}P(\partial)\partial_u b_a .
\]
It satisfies $\|w_a\|_\infty+a\|\nabla w_a\|_\infty\ll1$ and $\int w_a^2\dd t\gg l_a^s$. For the latter, the term differentiating the phase every time has coefficient $A\psi$ times the product of the indicated projections. The squared oscillation has mean term $1/2$ and integrated oscillatory error $O((a/l_a)l_a^s)$ by integration by parts. The remaining derivative assignments are $O(a/l_a)$ pointwise. Haar density is bounded below on the chart.

Uniformly in $\xi$,
\[
         |\widehat b_a(\xi)|\ll_J (a l_a)^{s/2}
                                  (1+a|\xi|)^{-J}.
\]
Indeed, on rescaling, the Fourier phase adds a linear function to either quadratic. The nondegenerate quadratic estimate is uniform in this linear function, as follows also by Fourier inversion of $\psi$ and the Gaussian integral. When $a|\xi|$ is large, integration by parts in the direction of $\xi$ gives $O_j(l_a^s(l_a|\xi|)^{-j})$, which implies the stated decay. Thus the contribution to $\widehat f$ is at most
\[
 C_J\,a^h(al_a)^{s/2}\,(a|\xi|)(1+a|\xi|)^{-J}
       = C_J B\,(a|\xi|)(1+a|\xi|)^{-J}.
\]
The sum is $O(B)$ at every frequency. A sufficiently small fixed multiplier gives an admissible law with bounded density, after normalization.

Use $a w_a$ as a Lipschitz test supported in the projected cube. In the conditional law its integral changes by $\gg a l_a^s$, since the component mass change contributes only $O(B a l_a^s)$. For any coupling the event that at least one endpoint is in the cube has probability $O(l_a^s)$. On this event the integral of $Z$ is $\gg a l_a^s$, by the test. H\"older's inequality gives a contribution $\gg a^p l_a^s$ to the $p$th moment on this event. Each pair is counted at most twice because the cubes are disjoint. For $p<D$ the first scale suffices. For $p=D$ every scale contributes $\gg B^2$, and there are $\asymp\log(2/B)$ scales. This proves Theorem~\ref{trans}.

\section{Prime intervals and least norms}\label{arithmetic}

\subsection{The analytic input}

We explain precisely which part of the argument uses the arithmetic tensor curve. We use the results of Papers VII and VIII as hypotheses for the number field applications. The group estimates above require no arithmetic hypothesis. In fact the applications hold with the analytic hypothesis of \cite[Hypothesis 2.1]{Shu} alone, for any assignment of good classes satisfying it.

For compact coefficients the prime inner product of \cite[Proposition 2.2]{VI} identifies the limiting average of a character times a conjugate character with the dimension of an intertwining space. In the special case of the trivial second character, the main term is the dimension of fixed vectors. Our use of character bounds requires quantitative control as the first character varies.

Inflate $\pi$ from $G$ to $Z_F$, trivially on the real factor. This is an irreducible unitary parameter. By global and local reciprocity \cite[Theorems 1.1 and 1.2]{VIII} it gives a centered cuspidal representation on $\mathrm{GL}_{d_\pi}$ over $F$ with the prescribed local parameters. To fix conventions, the positive return lifts arithmetic Frobenius. The parameter in Paper VIII is the dual of the coefficient on positive returns, so we evaluate the parameter on the \emph{inverse} return. At a good place the trace of the $j$th power of the Satake class is then $\chi_\pi(g_v^j)$. A return in the presence of ramification is used only after passing to an unramified quotient.

By \cite[Theorems 1.1 and 1.2]{VII} the completed standard functions have their zeros on the critical line and every local representation is tempered. The only imaginary norm power in this family is the trivial character by centeredness and surjectivity. Thus the pole terms occur precisely for $\pi=\mathbf 1$. Use the standard functional equation and order at most one after pole removal as in \cite{VII}. The finite inverse roots have modulus at most one, and in the convention $\Gamma_{\R}(s+\mu_j)$ the archimedean shifts have nonnegative real parts.

We recall the uniformity argument of \cite[Section 2.1]{Shu}. Fix a faithful unitary representation of $G$. Its finitely many constituents are simultaneously unramified outside a fixed finite set, so the images of inertia and the local monodromy group are trivial there in the quotient itself. At a remaining finite place the inertia image is finite, being a profinite closed subgroup of a compact Lie group. A fixed upper ramification break therefore works for every $\pi$. The wild codimension integral is bounded by that break times $d_\pi$, and the remaining codimension is at most $d_\pi$. Including the field discriminant gives $\log Q_\pi\ll d_\pi$ for the conductor in the completed function. At infinity the images of argument and log modulus have fixed infinitesimal generators. The operator norm of their action in $\pi$ is $O(1+N_\pi)$ by the Casimir bound, so $|\mu_j|\ll1+N_\pi$, allowing bounded sign shifts. All these arguments apply to disconnected $G$.

For clarity we state the estimate we use. Write $H_0=H_*$ in this section and put $\alpha_\infty=0$, $\alpha_2=1/2$, $B_p=1/T_p$. For $1\le bH_*\le H_*$ take
\[
 w_y(x)=w((x-y-c)/(bH_*))\,\Omega(x/X),\qquad 0\le c\le H_*,
\]
where $w$ and $\Omega$ are smooth with uniformly bounded supports and derivatives, and $\Omega$ is supported in a compact subinterval of $(0,\infty)$. Set
\[
 \nu_{w,y}=H_*^{-1}\sum_v (\log q_v)w_y(q_v)\delta_{g_v},\qquad
 m_{w,y}=H_*^{-1}\int w_y(x)\dd x .
\]
All sums omit bad places. Lemma 3.1 of \cite{Shu} gives, including the trivial character,
\begin{align}
 \|\langle\nu_{w,y}-m_{w,y}\mu,\chi_\pi\rangle\|_p
 &\ll \frac{d_\pi}{H_*}\begin{cases}
                 \sqrt X, &p=\infty,\\
                 \sqrt{bH_*}, &p=2
               \end{cases}
      \log\big(2+N_\pi+X/(bH_*)\big)\notag\\
 &\ll d_\pi B_p b^{\alpha_p}
          \big(1+\log(2+N_\pi)/\log(2X)\big).
 \label{analytic}
\end{align}
The Casimir frequency in that lemma is comparable to $1+N_\pi$. The estimate concerns primes themselves after the removal of higher powers. To count with unit weights take $\Omega(x/X)=\log X/\log x$ over the range used and divide the total by its continuous main mass. For large $X$ this uses uniformly smooth cutoffs on, for example, $[1/2,4]$ in $x/X$, and the main mass is comparable to one. Throughout we may restrict to large $X$.

\subsection{Spatial and temporal brackets}

We give the details for the two simultaneous suprema in Theorem~\ref{primes}. Decompose the interval indicator by positive smooth terms at scales $b=2^{-j}$ as in \cite[Section 3]{Shu}. More explicitly take $\phi$ smooth increasing from zero to one on $[1/4,1/2]$, constant outside, and use the first term and successive differences of
\[
     \phi(2^j t)\phi(2^j(1-t)),\qquad t=(x-y)/H_*,\quad j\ge0 .
\]
Each difference consists of at most two terms of the above form, with offsets $0,H_*$. The positive remainder after any scale $b$ is bounded by two smooth positive endpoint majorants of that scale, including the endpoints themselves. All weights include a fixed smooth factor equal to the desired $\Omega$ on the interval. Each smooth mass is $O(b)$.

Use $L_*=1$ for polyhedra and $L_*=L_0$ for balls. We may assume the family is nonempty and take $r_0$ small so that $L_0\le1$. Write
\[
           z=T_p L_* b^{1-\alpha_p}.
\]
Use the smooth terms down to the last dyadic scale with $z\ge1$, and use the majorants at that scale, where $z\asymp1$. All these scales have $bH_*\ge1$, since $H_*/T_\infty=\sqrt X\log(2X)$ and $H_*/T_2^2=\log^2(2X)$.

For a polyhedral test on one smooth term apply~\eqref{polybr} with tolerance $1/z$ and frequency bound a sufficiently large fixed power of $X$. The integral error is $O(bR_{m,k}(1/z))$. For the spectral error take the supremum of each coefficient over the offsets \emph{before} applying~\eqref{analytic} and the triangle inequality. The common envelope in~\eqref{polybr} gives the same bound since $B_pb^{\alpha_p}=b/z$ here. Tolerances bounded below by a fixed constant require only the total mass bound. For a signed smooth weight use a difference of nonnegative cutoffs. For the time remainder positivity gives $O(b)$ in norm at the last scale. Summing for $m>0$ gives
\[
       \sum_{z\ge1} bR_{m,k}(1/z)\ll R_{m,k}(1/T_p)
\]
since $1-(1-\alpha_p)/(m+1)>0$. This also gives an upper bound for $m=0$ of order $B_2\log^k(2/B_2)$ in mean square norm and $B_\infty\log^{k+1}(2/B_\infty)$ uniformly.

For balls we need a different common estimate. On the chosen component at most $O((1+N)^s)$ characters of $G$ of frequency at most $N$ have nonzero restriction, all of dimension $O((1+N)^h)$ by Lemma~\ref{weyl}. Write $E_{\pi,y}$ for the character error on the left of~\eqref{analytic} before taking the norm. For $1\le N\le X^{C_3}$ we have
\begin{equation}\label{square}
       \left\|\left(\sum_{N_\pi\le N}'|E_{\pi,y}|^2\right)^{1/2}\right\|_p
                        \ll B_p b^{\alpha_p}N^{D/2},
\end{equation}
where the prime discards zero restrictions. For $p=2$ this is obtained by summing the second moments. The same expression works for \emph{every} center.

Pair the initial bracket and the successive differences in~\eqref{ballapprox} with the errors by Cauchy--Schwarz, using Bessel's inequality for the coefficients of the averaged brackets. Up to $Nr=Z$ with $Z$ dyadic, the norm of the supremum of the relative error on the smooth term is bounded by
\[
 C\left(\frac bZ+\frac{B_p b^{\alpha_p}}{L_0}
              \sum_{1\le2^i\le Z} 2^{i(D-1)/2}\right).
\]
Indeed $\sqrt V\, r^{D/2}=L$, and each difference gains $(2^i)^{-1/2}$ in its norm. The upper and lower brackets apply because the weights are positive. Choose $Z\asymp z^{2/(D+1)}$. All frequencies here are polynomial in $X$, since $1/T_p\le L_0\le C r^{s+h}$. This gives $O(b z^{-2/(D+1)})$ for $D>1$. The endpoint majorants cost $O(b)$ in relative units by the same argument at $Z=1$, even for balls of very small mass. Summation is geometric since $2/(D+1)<1$. This proves Theorem~\ref{primes}.

For a prefix sum partition into dyadic intervals with lengths comparable to their starting points. Apply the estimates to ordinary counts and add, using the interval main masses as weights. For~\eqref{symplectic} the sum is dominated by a geometric series with exponent $1-1/(4g)>0$. The error of the total count has smaller order by~\eqref{analytic} for the constant test and the temporal decomposition. Dividing by the actual count gives the same estimate.

\subsection{A least norm bound uniform at singular classes}

\begin{corollary}\label{linnik}
For every center and sufficiently small radius there is a good prime with
\[
                g_v\in U(t,r),\qquad
                q_v\ll L(t,r)^{-2}\log^2(2/r).
\]
\end{corollary}

\begin{proof}
Take a fixed nonnegative smooth weight supported in $(X,2X)$, of integral $X$, with $H_*=X$. Use a lower bracket in~\eqref{ballapprox} with $Nr$ a sufficiently large constant so its integral is $\gg V$. By the first line of~\eqref{analytic} and~\eqref{ltwo} the error is at most $C(V/L)X^{-1/2}\log(2/r)$. Taking $X$ a sufficiently large constant times the displayed bound proves the result, also in dimension parameter $D=1$.
\end{proof}

\section{Simultaneous allocation of prime classes}\label{prtransport}

Use the arithmetic assumptions of Section~\ref{arithmetic}, $D>2$ and $s>0$. Restrict the actual primes of the interval to $\mathcal O$ and normalize to a probability, with either equal weights or weights $\log q_v$. Denote its class law by $\sigma_y$. Write $\mu_0$ for the conditional Haar law on classes. An allocation means a coupling of $\mu_0$ with $\sigma_y$. With equal weights this amounts to assigning equal masses to the individual primes, allowing a split between repeated classes.

\begin{theorem}\label{alloc}
If $B_\infty=1/T_\infty$ is sufficiently small, every interval admits a single allocation satisfying~\eqref{localZ} and~\eqref{weakZ} with $B=B_\infty$ and $M=\infty$. In particular all the upper bounds in~\eqref{wp} hold.

Suppose instead that $B_2=1/T_2$ is sufficiently small. There are allocations $\gamma_y$ with the following properties. For each $B_2\le b\le1$ and $0<r\le a_0$, outside a set of $y$ of relative measure $\ll (B_2/b)^2$,
\begin{equation}\label{localprime}
 (x,z)\in\supp\gamma_y,\quad \max\{L(x,r),L(z,r)\}\ge b
                 \quad\Longrightarrow\quad \dist(x,z)\le Cr .
\end{equation}
In particular $W_\infty\ll H_b$ with the same exceptional measure bound. Also for $u>0$,
\begin{equation}\label{avtail}
        \frac1X\int_X^{2X}\gamma_y\{\dist(x,z)>u\}\dd y
                                      \ll B_2^2 u^{-D}.
\end{equation}
Intervals with no retained primes are counted as exceptional in~\eqref{localprime} and contribute one to the integrand of~\eqref{avtail} for $0<u\le\diam(\mathbb T/\calF)$, zero above. The exceptional sets may depend on $b,r$. The allocations do not.
\end{theorem}

For products of independent non-CM elliptic curve angles the uniform global transport bounds at sharp prime cutoffs, with additional finite filters and possible repetitions, are in \cite[Theorem F]{OM}. Our proof uses a related positive decomposition in time. The local assertion distinguishes, in a single allocation, every degree of proximity to the walls. The estimate in mean square allows $H_*$ much smaller than $\sqrt X$.

\subsection{Uniform intervals}

Let $\Lambda_y$ be the unnormalized lift to $K$ of the prime measure on $\mathcal O$ divided by $\mu(\mathcal O)$, using $\Omega$ as in Section~\ref{arithmetic}. Make the same definition for smooth time weights. The lift is linear. For a smooth term at scale $b$, subtract its continuous main term $m_{w,y}\dd x$ on $K$. The resulting measure has character errors in the norm of~\eqref{analytic} bounded by
\begin{equation}\label{folded}
       C B_p b^{\alpha_p}(1+|\omega|)^h
             \big(1+\log(2+|\omega|)/\log(2X)\big)
\end{equation}
including the constant. This follows just as in~\eqref{liftmom}, since the character expansion after averaging uses frequencies $O(1+|\omega|)$. Apply~\eqref{smooth} to the density and flux kernels at radius $a\ge X^{-1}$, first with $p=\infty$. The two bounds for a smooth term are $O(B_\infty/L(x,a))$ pointwise and $O(B_\infty a^{-D/2})$ in $L^2(K)$.

Write $B=B_\infty$ and $m_y$ for the continuous main mass of the full interval. Stop the temporal decomposition at any dyadic width $w$ with $wH_*\ge1$. The difference $\Lambda_y(K)-m_y$ is $O(w+(1+\log(1/w))B)$ by the constant test, so the actual mass is bounded above and away from zero by taking $w\asymp B$. Run the flow with $\lambda_y=\Lambda_y/\Lambda_y(K)$. At a fixed radius $a$, for every such choice of $w$ we have
\begin{align}
 |J_a(x)|+|\rho_a(x)-1|
    &\ll w+(1+\log(1/w))B/L(x,a),\label{pointtime}\\
 |J_a(x)|+|\rho_a(x)-1|&\le Cw+e_a(x),\qquad
    \|e_a\|_2\ll (1+\log(1/w))B a^{-D/2}.\label{normtime}
\end{align}
Indeed the smooth terms contribute the logarithmic number of bounds just proved. For the remainder, use $|k_{a,i}|\le k_a$ and positivity to dominate it by the densities for the two endpoint majorants. Their main terms are $O(w)$. Subtracting the actual total mass instead of $m_y$ in the density error is covered by the constant test at this same width. These estimates hold for the full interval, so the choice of $w$ can vary even with the spatial point.

For a path ending at $z$ take $R=R_B(z)$ and $w\asymp(R/a)^2$ for $a\ge C R$. This is allowed since $R\gg B^{1/(s+h)}$ and $H_* B^2=X\log^2(2X)/H_*\gg1$. At the path position the bound in~\eqref{pointtime} is at most
\[
         C'\left((R/a)^2+(1+\log(a/R))(R/a)^{s+h}\right).
\]
It is small in this range for large $C$ and its integral is $O(R)$. At the top scale the same estimate holds uniformly in space because $L(x,a_0)\asymp1$. This proves~\eqref{localZ} as before. For the tail we need only $B^{2/D}\le u\ll H_B$. In~\eqref{normtime} use $w\asymp(u/a)^2$ for $a\ge C u$. Here $H_*u^2\gg1$ as well. The deterministic part integrates to $O(u)$, and by~\eqref{flux} the other part has integrated norm at most
\[
              C B\int_{Cu}^{a_0}(1+\log(a/u))a^{-D/2}\dd a
                                \ll B u^{1-D/2}.
\]
At $a_0$ use~\eqref{pointtime} with the same choice of $w$ for the initial flow. This gives~\eqref{weakZ}. The flow itself never depends on $R$ or $u$.

\subsection{Mean square in the interval position}

Now put $B=B_2$. Sum~\eqref{folded} over all smooth dyadic terms of width at least $1/H_*$. Their factors $b^{1/2}$ sum to a constant. The remaining two intervals have bounded length and contain $O_F(1)$ prime ideals since norms are integers and at most $[F:\Q]$ prime ideals have a given norm. The absolute test cost there is $O((1+|\omega|)^{h'}\log(2X)/H_*)$ by the ordinary dimension formula on $K$. This proves~\eqref{folded} for the sharp interval with $b=1$ and $p=2$. Except on a set of relative measure $O(B^2)$, $\Lambda_y(K)$ is bounded below. Normalize there and use Haar temporarily on the exceptional set. After subtracting Haar the $L^2(\dd y/X)$ coefficient bounds still hold, by the constant test and orthogonality to constants.

Here is the spatial uniformity needed in this argument. With $a_j=2^{-j}a_0\ge X^{-1}$ there exist nonnegative functions $G_j(y)$ with $\|G_j\|_2\ll B$ such that for $a_j/2\le a\le a_j$,
\begin{equation}\label{randomG}
   |J_a(x)|+|\rho_a(x)-1|\ll G_j(y)/L(x,a),\qquad
   \|J_a\|_{L^2(K)}+\|\rho_a-1\|_{L^2(K)}
                             \ll G_j(y)a^{-D/2}.
\end{equation}
Indeed in a shell $N$ take the square root of the sum of squares of the character errors on $K$, divided by $N^{D/2}$. Its norm in $y$ is $O(B(1+\log(2+N)/\log(2X)))$. The sum of absolute coefficients is at most $C N^{s/2}$ times their Euclidean norm. The proof of~\eqref{smooth} now gives~\eqref{randomG} by summing these normalized shell quantities with weights $C\min((Na_j)^{D/2},(Na_j)^{-2})$. The pointwise exponent at low frequency is $s+h\ge D/2$, and one chooses sufficiently many Laplacians at high frequency. These weights have bounded sum even with the logarithm in the norm estimate.

Discard also the exceptional intervals where $G_0$ exceeds a sufficiently small constant. On the remaining intervals the initial Poisson flow costs $O(G_0)$ and we can run exactly the same dilation flow. Use arbitrary allocations on all discarded intervals having primes. There are only finitely many possible empirical probability measures for fixed $X,H_*$, so endpoint limits can be chosen measurably, choosing the same limit for equal laws. The bounds used on each good interval persist for every such limit.

To prove~\eqref{localprime} we may suppose $L(t,r)\ge b$ for some $t$, hence $r\gg B^{1/(s+h)}$ and $r\ge 2/X$ for large $X$. Choose $0<\delta<s+h-1$. Except on a set of relative measure $O_\eps((B/b)^2)$ we have
\[
                G_j(y)\le\eps b(a_j/r)^\delta
                                  \qquad (a_j\ge r).
\]
This follows by Chebyshev and a geometric sum. If $L(t,r)\ge b$, within distance $a$ of $t$ at any $a\ge r$ up to $a_0$, the right side of the pointwise estimate in~\eqref{randomG} is at most $C\eps(r/a)^{s+h-\delta}$. The initial flow costs $O(\eps r)$, using $b\ll r^{s+h}$ and the bound at $j=0$. For a terminal endpoint $t$, the path is within $a$ automatically. For a starting endpoint $t$, it stays within $a$ down to $r$ by continuity, since up to the first putative exit its integrated length is at most $C'\eps r<r/2$ for fixed small $\eps$. The remaining length is at most $r$. On passing to endpoint limits one can use $b/2$ in the estimates to cover equality in the closed support assertion. This proves~\eqref{localprime}. Taking $r=H_b$ gives $L(t,r)\ge b$ everywhere, with the diameter bound sufficient if $H_b>a_0$.

Finally apply~\eqref{flux} with $b_a=0$ and~\eqref{randomG}, taking the norm in both $y$ and the paths, down to radius $u$. For $B^{2/D}\le u<a_0$ the integrated norm is $O(Bu^{1-D/2})$ on the good intervals. The smaller scales cost at most $u$. Discarded intervals add probability $O(B^2)$. This proves~\eqref{avtail} by Chebyshev and rescaling, using the diameter for the remaining large levels and the trivial bound for small levels.

\section{All places above one prime}\label{cycles}

An application of the component formula distinguishes two degrees. If a prime of $F$ has a place of degree $f$ over it in an extension $L$, its Frobenius returns after $f$ steps on the embeddings of $L$. The orbit of the geometric isogeny class of a curve on those embeddings can close sooner. The second length controls the error exponent. The quotient of the two lengths controls the power of a random matrix in the limit law.

Let $L/F$ be any finite extension of number fields and $E_1,\ldots,E_a$ elliptic curves over $L$. For a good unramified prime $v$ of $F$ record all the rows
\begin{equation}\label{rows}
       \left(f_{u/v},\left(\frac{q_u+1-\#E_i(k_u)}{\sqrt{q_u}}
                                   \right)_{1\le i\le a}\right),
                            \qquad u\mid v .
\end{equation}
Within each degree the rows are unordered. The interval in the following result is imposed on $q_v$, even when all the upper norms are higher powers. Tests on the rows may count those satisfying a fixed Boolean combination of trace interval conditions, and use Boolean combinations of such counts. The number of conditions is bounded, but the intervals may vary.

Index the conjugate curves by pairs $(i,\sigma)$ with $\sigma:L\to\overline F$ over $F$. Partition them by geometric isogeny, retaining the sheet label $\sigma$. An element of the absolute Galois group of $F$ permutes the sheets and these isogeny classes. We call a class a CM class if its curves have complex multiplication. The action fixes each CM class, since it preserves the imaginary quadratic endomorphism field and curves with the same such field are geometrically isogenous. Indeed their complex lattices are homothetic to commensurable lattices in that field, and isogenies descend to the algebraic closure by algebraicity of finite torsion.

\begin{theorem}\label{rowthm}
Assume the number field hypotheses of Section~\ref{arithmetic} and geometric reciprocity \cite[Theorem 1.1]{VI}. There is a finite Galois quotient $\Gamma$ over $F$, which can include any prescribed finite Galois record, on whose conjugacy classes the following rule gives the joint law of~\eqref{rows}. Choose an element of the class, using inverse Frobenius throughout.

For each cycle $c$ on the non-CM isogeny classes take independently an angle $\theta_c$ in $[0,\pi]$ with density $(2/\pi)\sin^2\theta_c$. Write $e_c$ for the length of that cycle. For a sheet cycle of length $f$ and a curve whose isogeny class belongs to $c$, the entry in its row is
\begin{equation}\label{return}
             2\epsilon\,\cos((f/e_c)\theta_c),\qquad
             e_c\mid f,\qquad \epsilon\in\{1,-1\}.
\end{equation}
The signs on this component are fixed by the transition matrices described below. For each CM class on which the element fixes the endomorphisms use an independent uniform angle $\phi$ on a full circle. Its entries have the form $2\cos(f\phi+\alpha)$ with fixed phases on the component. For a CM class on which the element conjugates the endomorphisms, the entries are constants, zero for odd $f$.

Let $m=\max_c e_c$ and $k=\#\{c:e_c=m\}$ when there are non-CM classes. In the notation of Theorem~\ref{primes} the error for the joint event consisting of the specified conjugacy class and a row test, in either norm with the supremum over the intervals inside the norm, is
\[
                 O\left(T_p^{-1/(m+1)}\log^{k-1}(2T_p)\right).
\]
The main term is the probability from the rule times the class proportion in $\Gamma$. With CM classes only, write $k$ for the number with uniform angles. The bounds are $O(T_\infty^{-1}\log^{k+1}(2T_\infty))$ and $O(T_2^{-1}\log^k(2T_2))$. With non-CM classes the power and logarithm in the rule for the moment tolerance, $R_{m,k}(B)$, are sharp even for tests of the unordered rows.
\end{theorem}

\begin{proof}
We supply the group construction to account for dependencies and signs. Use the normalized compact representations of $K_L$ obtained from the rational Tate modules by \cite[Theorem 1.1]{VI}. They have determinant one by the cyclotomic determinant and take values in $\SU(2)$ in unitary bases. On a positive good return their traces are the entries of~\eqref{rows}. Inversion preserves each trace. Use coset representatives of $K_F/K_L$ to form the induced block permutation representations, keeping the permutation on the sheets as well. For each step from sheet $\sigma$ to sheet $\sigma'$ the block is the original representation evaluated on $t_{\sigma'}^{-1}g t_\sigma$, with $t_\sigma$ the chosen representatives. The sheet identification and the returning block computation are \cite[Lemma 2.1]{VI}. In particular the product around a sheet cycle is the upper return, up to conjugacy. This uses the whole cycle in the proof of that lemma, including cycles invisible to the trace of a first power.

Let $G$ be the joint compact image including the prescribed finite record, and use $\Gamma=G/G^\circ$. Every finite quotient of $K_F$ here factors through the absolute Galois group under the stated hypotheses. To see this from \cite[Theorem 1.1]{VI}, a finite-image representation is algebraic at the infinite places. Its inverse geometric representation has finite image as well. All tensor powers and their duals use only a fixed finite set of simple constituents, by the tensor correspondence. Thus the algebra of matrix entries of all these powers is finite dimensional and separates points of the image. A finite dimensional algebra of functions separates at most finitely many points, by interpolation on finite subsets. The finite representation assertion of that theorem now applies. In particular one can pass to a finite normal extension to compute the connected image. The preimage in $K_F$ of its Galois subgroup has finite index and its image contains the connected component.

Over a sufficiently large finite normal extension $N$ containing the conjugates of $L$, the isogenies within each class and all its endomorphisms are defined. We can enlarge $N$ to kill the component group as just explained. The image of $K_N$ is then exactly $G^\circ$. By restriction and field transport in \cite{VI} the blocks are the normalized representations of the conjugate curves. Faltings' semisimplicity and isogeny theorem \cite{Fal}, transported by the same tensor correspondence, computes their intertwining spaces. For the unnormalized coefficients the common time character cancels in these spaces. In particular equivalent representations occur exactly within one geometric isogeny class. After unitary identifications the copies in that class agree on $K_N$.

For a non-CM class the representation is irreducible on every such finite restriction by its scalar endomorphism algebra. Its connected image is $\SU(2)$ since a proper connected subgroup has abelian Lie algebra. A CM class gives a full circle, since its commutant has complex dimension two and a connected subgroup with that commutant is a maximal torus. Distinct non-CM classes give the full product of the corresponding simple groups. Indeed in the semisimple Lie algebra of the connected image each surjection to $\mathfrak{su}(2)$ uses just one simple ideal, mapping isomorphically. If two used the same ideal, the maps would agree up to an inner automorphism, since all automorphisms of $\mathfrak{su}(2)$ are inner. Connectedness would give equivalent representations, a contradiction.

For completeness, the CM circles are also independent even when some endomorphism fields lie in the base. Include temporarily all conjugates over $\Q$ and take $N$ normal over $\Q$ large enough for this enlarged list. Projection of connected images gives the original connected image since the groups in question have finite index before taking images. The conjugation action on the Lie algebra of the CM circles for this enlarged list is the sum, on the ambient circle coordinates, of the distinct quadratic characters of the imaginary quadratic fields. Indeed the two eigenlines are the two embeddings of the endomorphism field. A field automorphism acts on the scalar on a differential by its restriction to that field. Isogenies between the conjugates identify these scalars, since differentials intertwine the endomorphisms in characteristic zero. Thus the two lines are preserved or interchanged exactly according to the quadratic character. More explicitly, the endomorphism algebra over the normal field occurs inside the endomorphisms of the induced Tate modules as the commutant of the restricted action by \cite{Fal}. This commutant is stable under the full group and the action on it factors through the finite quotient. Restriction, tensors, direct sums over the sheets and finite representations in \cite[Theorem 1.1]{VI} therefore give this very action on the compact side. The projected Lie subspace is invariant and surjects onto each coordinate. Averaging against each distinct character projects onto that one coordinate, so the subspace is the whole sum. The derived algebra maps to zero in the abelian factors, while the center maps into the center of each simple Lie algebra by surjectivity, hence to zero. This proves the full product assertion with one factor per class.

Take a representative of the desired component. Its transition matrices between copies of a given pair of non-CM classes induce a common inner automorphism on the corresponding $\SU(2)$ factor. By multiplying on the left by an element of $G^\circ$ we may cancel this inner action for each receiving class. All those transitions now equal $\pm I$, by the centralizer in $\SU(2)$. The sign $\epsilon$ in~\eqref{return} is the product of these signs in the sheet cycle for that curve. With an independent Haar matrix on each class, one traversal of the class cycle gives a Haar product, the same up to cyclic conjugacy for all starting classes in it. Distinct cycles give independent products. The sheet cycle goes around the class cycle $f/e_c$ times, giving~\eqref{return}. Changes of representative after the normalization amount to central signs in these factors, which leave the law invariant. Changing the element within its component conjugacy class transports the entire record by conjugacy.

For a CM class the transitions all belong to the normalizer of the same circle, in bases identified on $K_N$. They act by a common sign on the circle. If positive, multiplying each transition by the same circle element of angle $\phi$ gives the stated angle $f\phi+\alpha$, where $\alpha$ is the sum of the fixed transition angles. If negative they all invert the circle. For even $f$ the variable angles cancel in pairs. For odd $f$ the product is antidiagonal with trace zero. Thus all constants and phases used by the rule can be read from a representative and the isogeny identifications.

On this component every row condition pulls back to a Boolean combination of a bounded number of coordinate intervals. In~\eqref{tor} each non-CM cycle contributes rank one with $e_c$ copies of the coroot direction. A varying CM coordinate sees none. Theorem~\ref{primes} and the $m=0$ estimate in Section~\ref{arithmetic} give exactly the claimed errors. When the entire record is constant use the finite quotient tests directly. For sharpness choose one entry from each maximal cycle. At a generic point these entries have nonzero derivatives and their values are different from all other entries except identical functions of the same variable. Require the occurrence of an entry in each of several small fixed intervals, one endpoint through each selected value. In this regular patch these are $k$ incident coordinate faces even without labels. The perturbation of Section~\ref{flatlower} applies on the patch, proving sharpness in the moment problem.
\end{proof}

For example suppose $L/F$ is quadratic and there is one non-CM curve. For geometrically nonisogenous conjugates the split data give two independent semicircle variables and the inert trace gives one semicircle variable. The uniform error orders are $T_\infty^{-1/2}\log(2T_\infty)$ and $T_\infty^{-1/3}$ respectively. For geometrically isogenous conjugates an inert row has trace $\epsilon(x^2-2)$ with $x$ semicircular and the order is $T_\infty^{-1/2}$ on each component. Goel \cite[Theorem B]{Goel} proves these limiting laws for quadratic extensions of totally real or CM fields. Chen \cite{ChenF} treats joint elliptic coefficients over a common number field and finite Frobenius conditions. The point here is the simultaneous rule for the entire collection over one lower prime, in general extensions with arbitrary repetitions, and the error determined by the longest cycle on the isogeny classes. The arithmetic description is conditional on the inputs to Theorem~\ref{rowthm}.

\subsection{Realization of the isogeny patterns}

One can prescribe all the identifications in the non-CM part of the rule. The following construction of the curves and the finite signs is unconditional.

\begin{proposition}\label{patterns}
Let $N/F$ be a finite Galois extension containing $L$ and its conjugates. Put $\Pi=\operatorname{Gal}(N/F)$, $\Sigma=\operatorname{Hom}_F(L,N)$ and $\mathcal I=\{1,\ldots,a\}\times\Sigma$. Every $\Pi$-invariant partition of $\mathcal I$ occurs as the partition into geometric isogeny classes of the conjugates of non-CM elliptic curves over $L$. The curves can be chosen with quadratic twists whose transition signs realize the full group
\[
                      \{1,-1\}^{\mathcal I}\rtimes\Pi
\]
in the finite record. In particular, over a fixed element of $\Pi$, the twist signs around the separate sheet cycles for all curves can be prescribed independently. The construction can be repeated with no geometric isogenies between the resulting lists.
\end{proposition}

\begin{proof}
Write the set of blocks as a disjoint union of transitive $\Pi$-sets $\Pi/H_j$ and put $D_j=N^{H_j}$. The image of the $i$th copy of $\Sigma$ is one of these transitive sets. An equivariant map to $\Pi/H_j$ is restriction along an $F$-embedding $\iota_i:D_j\to L$. Indeed the image of the inclusion $L\subset N$ is an embedding of $D_j$ fixed by $\operatorname{Gal}(N/L)$, and equivariance determines the rest.

Choose for each orbit a different rational prime $p_j>3$ splitting completely in a normal closure of $N$ over $\Q$. Choose one place of $D_j$ above $p_j$. By the Chinese remainder theorem take $a_j\in\mathcal O_{D_j}$ congruent to one there and zero at the other places above $p_j$. Then $J_j=a_j/p_j$ has negative valuation precisely at that one place. It occurs as a $j$-invariant over $D_j$, for example using the equation $y^2=x^3+3c x+2c$ with $c=J_j/(1728-J_j)$. The curve has no CM since CM invariants are integral. Moreover integrality of a $j$-invariant at a specified valuation is preserved by geometric isogeny. Indeed factor the isogeny into prime degrees and use the integral modular polynomial, monic in each variable, at every step \cite[Lectures 19 and 20]{Suth}.

The negative valuation sets on $N$ of the conjugate $J_j$ are pairwise disjoint. For different orbits this follows from the rational primes. Within an orbit, a place of $N$ above $p_j$ induces distinct places under the distinct embeddings of $D_j$ because $p_j$ splits completely. Thus the curves indexed by different blocks are geometrically nonisogenous. Pulling back by the $\iota_i$ gives precisely the required partition. New primes at every repetition separate the lists.

For each $i$ choose a further distinct rational prime splitting completely as before. Choose $d_i\in L^\times$ of valuation one at one place above this prime and zero at all the other places above \emph{all} the further primes, again by the Chinese remainder theorem. The square classes of $\sigma(d_i)$ for $(i,\sigma)\in\mathcal I$ are independent over $N$, by testing valuations over these split primes. The extension of $N$ obtained by adjoining their square roots has group $\{1,-1\}^{\mathcal I}$ over $N$. It is Galois over $F$. Permuting the chosen square roots according to the action on their squares lifts $\Pi$ as a subgroup, since the square-free monomials are an $N$-basis. Thus the finite record has the displayed group. Twisting the $i$th curve by $d_i$ preserves the geometric partition and multiplies each returning block by the corresponding product of transition signs. These products use disjoint sets of sign coordinates on the sheet cycles. This proves the assertion, with the usual simultaneous relabeling when the Frobenius record is specified only up to conjugacy.
\end{proof}

As a small example without a prescribed partition, take the curve
\[
            E\colon\quad y^2=x^3+x+3+\sqrt2
                   \quad\text{over }\Q(\sqrt2).
\]
At the two places over $7$ the reductions have constant terms $6,0$ and respectively $11,8$ points including infinity. Both are smooth. The two arithmetic Frobenius polynomials are $X^2+3X+7$ and $X^2+7$. Their multisets of $7$-adic root valuations are $\{0,1\}$ and $\{1/2,1/2\}$. They stay different under every common positive power. A geometric isogeny to the conjugate would give the same polynomials after passage to some finite extension at a common good place, a contradiction. This also excludes CM, since a CM conjugate has the same endomorphism field. Thus this example gives the two distinct split and inert exponents above.

\section{Trace disks at a moving boundary point}\label{trace}

A disk in the trace plane need not behave like a ball in angle space. We determine its sharp discrepancy on the entire boundary of the trace figure of $\SU(n)$, $n\ge3$. Write
\[
 s=n-1,\qquad h=n(n-1)/2,\qquad D=n^2-1,\qquad m=n-1 .
\]
The boundary, up to multiplication by an $n$th root of unity and complex conjugation, has the parametrization
\[
 z_d=(n-1)\ee^{-id/n}+\ee^{i(n-1)d/n},\qquad 0\le d\le\pi
\]
of the hypocycloid \cite[Sections 2 and 3]{Kai}, using trace rather than mean trace. Thus $d$ is an angle separation, not planar distance to a cusp. The point at $d=0$ is a cusp. Define
\begin{equation}\label{trscale}
 \begin{gathered}
 E(d,r)=\{g:|\tr(g)-z_d|\le r\},\qquad
 \delta=d+\sqrt r,\qquad w=r/\delta,\qquad
 b=\min(\delta,\sqrt{r/\delta}),\\
 S_\partial=\delta^m b^{h-m},\qquad
 V_\partial=w b^{s-1}S_\partial^2,\qquad
 L_\partial=\frac{r^{(D+1)/2}}{\delta}.
 \end{gathered}
\end{equation}

\begin{theorem}\label{edge}
Uniformly for $0\le d\le\pi$ and sufficiently small $r>0$, $\mu(E(d,r))\asymp V_\partial$. For laws satisfying~\eqref{test} through $M$,
\begin{equation}\label{trbound}
 \sup_\nu\frac{\mu(E(d,r))-\nu(E(d,r))}{\mu(E(d,r))}
 \asymp\min\left(1,\frac1{Mw}
                      +(B/L_\partial)^{2/(D+1)}\right).
\end{equation}
The order for absolute error in the same relative units is the same if $Mw\ge1$ and $B\le L_\partial$. There is an admissible law missing the disk entirely if $Mw\le c$ or $B\ge C L_\partial$. The assertions hold also for open disks and the rotated or conjugated targets.
\end{theorem}

The Haar mass changes form near $r\asymp d^3$ and again near $r\asymp d^2$. The threshold for a hole has just the second transition. For an ordinary boundary point the critical planar radius with all tests is of order $B^{2/n^2}$. At the cusp it is of order $B^{2/(n^2-1)}$. We prove this without assuming that $d$ stays on one side of either transition.

\subsection{Localization and shells}

Use angles in the hyperplane $E=\{\theta:\sum\theta_j=0\}$ and write $T(\theta)=\sum\ee^{i\theta_j}$. Set
\[
 e=(-1/n,\ldots,-1/n,(n-1)/n),\quad \kappa=|e|^2=(n-1)/n,
 \qquad \theta=\alpha e+y,\quad y\in E,\quad y_n=0 .
\]
Thus $T(de)=z_d$. We can permute coordinates when choosing the exceptional eigenvalue. We use Euclidean metric in these coordinates.

\begin{lemma}\label{trgeom}
The inverse image of the disk has lifts in the ball $|\theta|<\pi$ for small fixed $r$, satisfying
\begin{equation}\label{ann}
                 \big||\theta|^2-\kappa d^2\big|\le C r .
\end{equation}
It has weighted volume $\ll V_\partial$, with weight $A^2$. The part where
\[
                    \big||T(\theta)-z_d|-r\big|\le \epsilon r
\]
has weighted volume $O(\epsilon V_\partial)$ for $0<\epsilon\le 1/2$.

If $r\le c_0d^3$ with a sufficiently small fixed $c_0$, the set splits into $n$ separated pieces, one for each choice of exceptional coordinate. On each piece,
\begin{equation}\label{tube}
   |y|\ll b,\qquad |\alpha-d|\ll r/d^2,\qquad
       |\alpha-g(y)|\ll w,\qquad |\nabla g|\ll b/\delta ,
\end{equation}
for a smooth $g$ on a ball containing the projection. In the other range $b\asymp\delta$.
\end{lemma}

\begin{proof}
We first show uniqueness of the angles over a boundary point. Put $u_i=\theta_i+d/n$ modulo $2\pi$ in $[-\pi,\pi]$. At equality $T=z_d$,
\[
   \sum (1-\cos u_i)=1-\cos d,\qquad
       \sum(u_i-\sin u_i)\equiv d-\sin d\pmod{2\pi}.
\]
The function $f(1-\cos u)=u-\sin u$ on $0\le u\le\pi$ is strictly convex since its derivative is $\tan(u/2)$. Thus the absolute value of the second sum is at most $f(1-\cos d)=d-\sin d\le\pi$, strictly smaller if two summands have positive cosine deficit. This forces one exceptional angle $d$ and all others zero, allowing the identical endpoints at $\pm\pi$ and the all-zero case. Compactness gives localization when $d$ is bounded below.

When $d\to0$ and $r/d^3\to0$, the cosine deficit gives $u_i=O(d)$, and the determinant forces $\sum u_i=d$. Every limit $v_i$ of $u_i/d$ satisfies $\sum v_i^2=\sum v_i^3=1$ by Taylor expansion of the real and imaginary parts. Since $v_i\le1$, each nonzero $v_i$ must equal one. Hence for $r\le c_0 d^3$, up to permutation, we have $|\alpha-d|+|y|\le\eta d$ with $\eta$ as small as desired by fixing $c_0,r_0$ small enough. The same reasoning applies to the disk of radius $2r$ in this regime.

Write $u=\alpha-d$ and rotate the trace difference to
\begin{align}
 F+iJ&=\ee^{id/n-id/2}\big(T((d+u)e+y)-z_d\big)\notag\\
 &=\ee^{-id/2}
 \left(\ee^{-iu/n}\sum_{j<n}\ee^{iy_j}
           +\ee^{id}\ee^{i(n-1)u/n}-(n-1)-\ee^{id}\right).
 \label{rotate}
\end{align}
Now $-F_u\asymp d$, since at the center $F_u$ equals $-2\kappa\sin(d/2)$. The imaginary part satisfies
\[
    J=\tfrac12\sin(d/2)|y|^2+O(d u^2+(|u|+|y|)^3).
\]
Indeed the linear term is real, the mixed quadratic term vanishes by $\sum y_j=0$, and the pure $u^2$ coefficient in $J$ is $O(d)$. Consequently
\[
          d|u|\ll r+|y|^2,\qquad d|y|^2\ll r+d u^2 .
\]
The second inequality absorbs $O(\eta d|y|^2)$. Using $|u|\le\eta d$ in the last term gives $|y|^2\ll r/d$ and $|u|\ll r/d^2$. The root of $F=0$ in the $\alpha$ variable defines $g(y)$ on $|y|\le Cb$ by monotonicity, since $F$ at $u=0$ is $O(|y|^2)$. Choosing $c_0$ smaller ensures this entire ball lies in the above chart. Here $|\nabla_y F|\ll |y|$, proving~\eqref{tube}.

For $d$ bounded below these estimates immediately give~\eqref{ann}. For small $d$ in the same regime compare the real parts of $T(\theta)$ and $T(de)$ without rotation. The remainder after the quadratic term in the difference is $O(d^3|u|+d^2|y|^2)$, by the zero sum of the $y_j$ and Taylor expansion. This is $O(r)$, proving~\eqref{ann}. If instead $r>c_0d^3$, then $d$ is small, all principal angles are $O(\delta)$ by the real part, and the determinant implies that their sum is zero. The fourth order remainder is $O(\delta^4)=O(r)$. This proves~\eqref{ann} throughout. Since $\sqrt\kappa\,\pi<\pi$, the lifts stay strictly inside a single injective ball for small $r$.

In~\eqref{tube} the $m$ sine factors involving the last angle are $O(\delta)$, the others $O(b)$. The volume bound follows by integrating first in $\alpha$. Outside that regime use~\eqref{ann} with $b\asymp\delta$. The shell has volume $O(w\delta^{s-1})$ by polar coordinates, including $d\le\sqrt r$, and $|A|\ll\delta^h$.

For the thin layer first suppose $r\le C_4d^3$ for a large fixed $C_4$. In the intermediate range $c_0d^3<r\le C_4d^3$ we may take $b\asymp d$, all angles $O(d)$ and choose any last coordinate. In both ranges, in each chart the first $n-1$ angles vary in intervals of length $O(b)$ since $r/d^2\ll b$ in~\eqref{tube}. Freeze all of these except the first two. The Jacobian of $(\theta_1,\theta_2)\mapsto T(\theta)$ with the last angle constrained is
\[
       4\left|\sin\frac{\theta_1-\theta_2}{2}
               \sin\frac{\theta_1-\theta_n}{2}
               \sin\frac{\theta_2-\theta_n}{2}\right|.
\]
The multiplicity off its zero set is at most six. Indeed the three eigenvalues have fixed product and prescribed sum, so their second elementary symmetric function is the product times the conjugate of the sum. Dividing $A^2$ by this Jacobian leaves a bounded multiple of $\delta^{2m-2}b^{2(h-m)-1}$. The planar annulus has area $O(\epsilon r^2)$. After integration in the other $s-2$ variables we obtain
\[
    O(\epsilon r^2 b^{s-2}\delta^{2m-2}b^{2(h-m)-1})
                               =O(\epsilon V_\partial),
\]
using $b^2\asymp r/\delta$ in this range. The zero set of the Jacobian has measure zero.

For $r>C_4d^3$ the imaginary difference on the shell is $O(\delta^3)\le r/8$ if $C_4$ is large and $r_0$ small. Along a fixed ray, differentiate in $|\theta|^2$. The real derivative is $-1/2+O(\delta^2)$ and the imaginary derivative $O(\delta)$. Where the trace distance lies between $r/2$ and $3r/2$ its derivative therefore has absolute value bounded below, with one sign on each side of the unique possible real crossing. The permitted squared radii have total length $O(\epsilon r)$. Polar integration costs at most $C\delta^{s-2}$ since $s\ge2$, and $|A|^2\ll\delta^{2h}$. This proves the layer bound.
\end{proof}

\section{Resolving the two angular scales}\label{trsharp}

\subsection{A curved patch uniform through the transition}

\begin{lemma}\label{graph}
Write $l=b^2/\delta$. Near one piece of the outer boundary there is a ball of fixed positive radius in the $Y=y/b$ coordinates and a function $f$ on this ball such that in the region
\[
                   y=bY,\qquad |\alpha-f(Y)|\le c w
\]
the trace disk is given by $\alpha\le f(Y)$. On this region $|A|\asymp S_\partial$. The scaled derivatives of $A/S_\partial$ in $(Y,(\alpha-f(Y))/w)$ are bounded to every fixed order. The function $f$ satisfies
\[
 f\asymp\delta,\quad |\partial_Y^j f|\ll_j l\ (j\ge1),\quad
 -\nabla_Y^2 f\ge c l\,I .
\]
For $q(\theta)=\alpha-f(y/b)$ we have
\[
  |\partial_{v_j}q|\asymp
  \begin{cases}
     1&\text{for the $m$ cross differences},\\
     b/\delta&\text{for the other differences}.
  \end{cases}
\]
Here the coroots are the coordinate differences, viewed as vectors. All comparisons are uniform for small $r$.
\end{lemma}

\begin{proof}
We prove uniformity by considering every sequence $r\to0$, passing to subsequences with $d$ convergent. In each case the estimates hold with uniform constants along the subsequence. All the smooth convergence arguments below are on smaller fixed balls, in every fixed derivative order by Taylor expansion and implicit differentiation.

First let $d\to d_*>0$. In~\eqref{rotate} put $u=wU$, $y=bY$. The rotated difference divided by $r$ tends to
\[
      -c_* U-a_*|Y|^2+i b_*|Y|^2,\qquad
 c_*=\frac{2\kappa\sin(d_*/2)}{d_*},\quad
 a_*=\frac{\cos(d_*/2)}{2d_*},\quad b_*=\frac{\sin(d_*/2)}{2d_*}.
\]
The outer graph in the limit is
\[
        U=\frac{\sqrt{1-b_*^2|Y|^4}-a_*|Y|^2}{c_*}.
\]
Its Hessian is negative definite at small nonzero $Y$, even when $d_*=\pi$ and $a_*=0$. Its gradient is a nonzero multiple of $Y$ there. Take a small ball where the first $n-1$ entries of $Y$ are distinct. The derivative of the squared distance in $U$ is strictly positive at the outer graph. The implicit function theorem applies. Here $w\asymp l$, $|\nabla_Y f|/b=O(b/\delta)$ tends to zero, and the derivative along each within-block difference is bounded below in units of $b/\delta$. The cross differences have nonzero $\alpha$ component and their sine factors stay bounded away from zero.

Now let $d\to0$. In place of $U$ use the squared radius variable $P_1$ given by
\[
          \alpha=\left(d^2+(2rP_1-b^2|Y|^2)/\kappa\right)^{1/2}.
\]
For $P_1$ near one and $|Y|$ sufficiently small this is comparable to $\delta$. Indeed $d^2+r\asymp\delta^2$ and $b\le\delta$. In these coordinates the unrotated difference divided by $r$ has real part $-P_1+O(\delta)$, and imaginary part bounded in every fixed derivative order, with $P_1$ derivative $O(\delta)$. The imaginary part itself is $O(\delta+|Y|^2)$.

Here are details giving these estimates even if $r/d^3$ tends to zero. For each homogeneous power sum of degree $j\ge3$, subtract its value at $de$. The part from changing $\alpha$ alone is divisible by $\alpha-d$, and the expansion in $bY$ has zero linear part. Since
\[
  \alpha-d=\frac{2rP_1-b^2|Y|^2}{\kappa(\alpha+d)},
\]
the difference is $O_j(\delta^{j-2}(r+b^2|Y|^2))$. After fixed derivatives in $Y$ replace $|Y|^2$ by one in this bound. With at least one $P_1$ derivative the bound is $O_j(\delta^{j-2} r)$, using $\partial_{P_1}\alpha=r/(\kappa\alpha)$. The bounds sum in the exponential series, since the constants for fixed derivative order grow at most exponentially times a polynomial in $j$. Use $\delta b^2\le r$. The real remainder begins in degree four and the imaginary part in degree three, which gives the assertions.

We may pass to a smooth limit on a small ball and to limits of the bounded scalar ratios $r/b^2$, $b/\delta$ and $d/\delta$. The limiting squared trace distance in units $r^2$ is $P_1^2+I(Y)^2$ with $I(Y)=O(|Y|^2)$. Thus the outer solution $P_1=P_1(Y)$ tends smoothly to a function $1+O(|Y|^4)$. For $f(Y)=\alpha(P_1(Y),Y)$ we have
\[
  \frac{f(Y)-f(0)}{l}
  =\frac{\delta}{\kappa(f(Y)+f(0))}
       \left(\frac{2r}{b^2}(P_1(Y)-P_1(0))-|Y|^2\right).
\]
Its limit has Hessian at zero equal to a negative scalar times the identity. Choose $Y$ of small fixed positive norm in a direction with distinct entries in the block, then take a smaller ball about it. Every within-block gradient difference of the limiting function is bounded away from zero there. Moreover $|\nabla_Y f|/b\ll(b/\delta)|Y|$ there, by symmetry at zero and the Hessian bound. Thus the cross differences of $q$ stay nonzero, and the cross angular separations have magnitude comparable to $\delta$. A displacement of $c w$ in $\alpha$ changes $P_1$ by a small bounded amount and the trace distance crosses the boundary with positive derivative. This proves the graph assertion in the second case. The denominator bounds in both cases follow factor by factor from the within-block separations of size $b$, the cross separations, and $l,w\ll\delta$.
\end{proof}

The inner side of the patch already gives $\mu(E(d,r))\gg V_\partial$. Together with Lemma~\ref{trgeom} this proves the measure assertion.

\subsection{Spectral brackets in the two directions}

For a piece in~\eqref{tube} measure increments using the norm
\[
        \|\Delta\theta\|_* =|\Delta\alpha|/w + b|\Delta y|/r .
\]
In the range $r>c_0 d^3$ use $|\Delta\theta|/w$, comparable to this norm since $b\asymp\delta$. Use the induced distance on the torus. The weighted volume within distance $t$ of the boundary is
\begin{equation}\label{boxlayer}
        \ll V_\partial
            \begin{cases}t&0<t\le1,\\
              (1+t)^{C_5}&t\ge1.
            \end{cases}
\end{equation}
In fact for small $t$ the trace change is $O(rt)$, since its $\alpha$ derivative is $O(\delta)$ and its $y$ derivatives are $O(b)$ there. In the isotropic case use $\|\nabla T\|\ll\delta$ on the sum-zero plane. Apply Lemma~\ref{trgeom}. For larger $t$ the graph description~\eqref{tube} gives projection radius $O((1+t)b)$ and fiber length $O((1+t)w)$, since $(b/\delta)(r/b)=w$ and $r/b\ll b$. Indeed two original points contributing to one enlarged fiber have $y$ coordinates within $2tr/b$ of each other. The sine product is $O((1+t)^h S_\partial)$. In the isotropic range use~\eqref{ann} enlarged by $tw$ in radius and $b\asymp\delta$. These estimates on the Euclidean lifts also bound the volume after projection.

For dyadic $Z\ge1$ dilate the kernel of~\eqref{kernel} to widths $w/Z$ and $r/(bZ)$ in these coordinates before periodization. The same construction works for non-lattice axes by periodizing in $E$. The integral tail beyond distance $t$ in the new norm decays as $O_j((1+Zt)^{-j})$ for every fixed $j$, and a fixed fraction of the mass lies in a ball of radius $c/Z$ in that norm. As in~\eqref{ballapprox}, convolve the piece indicator plus or minus $C(1+Z\dist_*(\cdot,\partial\text{piece}))^{-j}$ with this kernel. By~\eqref{boxlayer} the integral error is $O(V_\partial/Z)$ and the weighted $L^2$ error is $O(\sqrt{V_\partial/Z})$. Use the piece brackets separately, summing after averaging. In the isotropic range there is one bracket for the whole set.

The Fourier support, also after multiplication by $A$ up to constants, has widths $O(Z/w)$ on the $\alpha$ axis and $O(Zb/r)$ in the $s-1$ other coordinates. These widths are bounded below at $Z=1$. The lattice count is bounded by a constant times their product. In~\eqref{lone} at most $m$ linear factors use the larger width, the others use only the transverse width. Thus the cost of an initial bracket at $Z=1$ is
\[
       \ll\sqrt{V_\partial}\,w^{-m-1/2}
                    (b/r)^{h-m+(s-1)/2}
          =V_\partial/L_\partial .
\]
By Cauchy--Schwarz the cost of a doubling difference at $Z$ is at most $C(V_\partial/L_\partial) Z^{(D-1)/2}$. The spectral cutoff required on $G$ is $O(Z/w)$. This proves the upper bound as in~\eqref{balance} when $Mw$ is sufficiently large. For $1\le Mw\le C_6$ enlarge $r$ by a sufficiently large fixed factor to use the initial bracket. The three quantities in~\eqref{trscale} change only by bounded factors and $w$ increases by at least the square root of the enlargement factor. The trivial deficit bound covers the unresolved range.

\section{Sharpness for trace disks}\label{trholes}

\subsection{The oscillating boundary}

On the patch of Lemma~\ref{graph} use a nonnegative smooth bump $\psi$ on the $Y$ ball and a smooth real bump $\phi$ on $(-1,1)$ with $\phi^{(h+j-1)}(0)\ne0$, where $j=\lceil(s-1)/2\rceil$. Take $0<t<c$ and write $a=wt$. In~\eqref{derivpert} use the primitive
\[
      F=\delta^h a^{h+j}\partial_\alpha^j
                    \big(\psi(y/b)\phi(q(\theta)/a)\big).
\]
The resulting perturbation has density $O(A^2)$ and integral on the disk of magnitude $\gg tV_\partial$. To verify both assertions use variables $Y$ and $q/a$. A cross derivative multiplied by $a$ acts on the second variable with coefficient $\partial_v q$ and on $Y$ with coefficients $O(a/b)$. A within-block derivative multiplied by $a\delta/b$ has coefficient $(\delta/b)\partial_v q$ on the second variable and coefficients $O(a\delta/b^2)=O(t)$ on $Y$. Here $r\ll b^2$, so also $a/b\ll t$. All the leading coefficients have bounded derivatives in $Y$, are independent of $q/a$ and have absolute value bounded below. Thus after the rescaling all terms except the full normal derivative are $O(t)$ inside the fixed support. The prefactor becomes $\delta^h(b/\delta)^{h-m}=S_\partial$. Integration over $q<0$ gives the asserted nonzero leading integral by the choice of $\phi$, the fixed signs and Lemma~\ref{graph}. Replacing $A$ by its value at $q=0$ costs $O(t^2 V_\partial)$.

Let $\xi_\alpha=\xi(e)$. Integration first in $\alpha$ and then in $Y$ gives, for arbitrary fixed $J$,
\[
  |\widehat F(\xi)|\ll_J
       \delta^h a^{h+1} b^{s-1}
       (a|\xi_\alpha|)^j(1+a|\xi_\alpha|)^{-J}
               (1+l|\xi_\alpha|)^{-(s-1)/2}.
\]
The last factor follows by stationary phase on the fixed $Y$ ball for the uniformly definite Hessian of $f/l$. Subtracting a constant from $f/l$ has no effect. The linear phase in $Y$ from the other frequency coordinates does not change the Hessian. Uniformity also follows by squaring the integral, translating one variable by a vector $u$, and integrating by parts in the direction of $u$ in the difference phase. Its derivative has magnitude $\gg |u|$ by definiteness after normalizing by $l$, and the integral of $(1+l|\xi_\alpha||u|)^{-J}$ in $u$ gives the squared bound.

As $a/l=rt/b^2\ll t$, the estimate is at most
\[
        C\delta^h a^{h+1} b^{s-1}(a/l)^{(s-1)/2}
            =C L_\partial t^{(D+1)/2}.
\]
Use~\eqref{derivpert} and normalize as in Section~\ref{roundlower}, taking $t$ a small constant times $\min(1,(B/L_\partial)^{2/(D+1)})$. This proves the moment part of the lower bound.

For the cutoff part, use a smooth bump on the same patch in the variables $Y,q/w$, nonnegative and positive somewhere on $q=0$, times $\sin(Kq/w)$ with $K=C(1+Mw)$. Multiply the Haar density by one plus a small multiple of this wave after deleting low frequencies in the $\alpha$ direction alone. More precisely the flow $\theta\mapsto\theta+\alpha e$ is periodic with period $2\pi n$. Remove its Fourier modes with $|\xi(e)|\le C_1(1+M)$, which covers every mode needed to pair with $A^2\chi_\pi$ through $M$. Each removed coefficient is $O_J(w K^{-J})$ uniformly on the torus, by integration by parts on the flow line since $q$ has derivative one along it. A period meets boundedly many translates of the lifted chart. Hence the correction is uniformly $O_J(K^{1-J})$. Its integral cost on the disk is $O_J(V_\partial K^{1-J})$. Integration of the wave up to $q=0$ has magnitude $\gg V_\partial/K$ by integration by parts twice, as in Section~\ref{waves}. The correction preserves positivity for a small multiplier and makes all tested moments exact.

\subsection{Removing a complete shell with all moments controlled}

It remains to obtain zero mass on the whole inverse image, including where several eigenvalues coincide. We prove a stronger fact. We can remove the entire shell~\eqref{ann} at cost $O(L_\partial)$ in the normalized moments, although the inverse image can occupy only a small fraction of that shell.

On $E$ write $\Delta(\theta)=\prod_{i<j}(\theta_i-\theta_j)$, choosing the same signs in $A$ and in $P$. This polynomial is harmonic. Its Laplacian is alternating of smaller degree and therefore vanishes, since every alternating polynomial is divisible by $\Delta$. For every smooth one-variable function $G$,
\begin{equation}\label{harmonic}
         P(\partial)G(|\theta|^2)
            =2^h\Delta(\theta)G^{(h)}(|\theta|^2).
\end{equation}
Indeed every term in the symmetric derivative tensor involving a second derivative of $|\theta|^2$ contracts a pair of indices in the harmonic polynomial. All higher derivatives of the squared norm vanish.

Fix $C_7$ larger than the constant in~\eqref{ann}. There is a real $g\in C_c^\infty(\R)$ with
\[
       g^{(h)}=1\ \text{on }[-C_7,C_7],\qquad g^{(h)}\le1,\qquad
       \int u^i g(u)\dd u=0\quad(0\le i<j)
\]
for $j=\lceil(s-1)/2\rceil$. To construct $g^{(h)}$, start with a smooth plateau between zero and one and cancel its moments of degrees $0$ through $h+j-1$. Choose $h+j$ bumps supported in $(1,2)$ with invertible moment matrix, for example by approximating point masses at distinct points. Dilate each as $R^{-1}\psi(u/R)$. The coefficients required to cancel the moments stay bounded as $R\to\infty$ by dividing row $i$ by $R^i$. Thus the correction has supremum less than one away from the plateau for fixed large $R$. Take the $h$th primitive from $-\infty$, which has compact support by the first $h$ cancellations. The rest give the asserted moments by integration by parts.

Set $a_*= \kappa d^2$, and on the torus use the lifted function
\[
              Q(\theta)=r^h g\big((|\theta|^2-a_*)/r\big).
\]
For small $r$ this is supported in a fixed ball of radius strictly less than $\pi$. We claim
\begin{equation}\label{Qcost}
                   \sup_\xi|\widehat Q(\xi)|\ll L_\partial .
\end{equation}
For $d\ll\sqrt r$ the integral bound gives $O(r^{h+s/2})$. Otherwise we can assume $a_*/r$ exceeds twice the support radius of $g$. In polar coordinates the Fourier integral is, up to constants,
\[
 r^{h+1}\int g(u)(a_*+ru)^{(s-2)/2}
          \widehat\sigma\big(\sqrt{a_*+ru}\,\xi\big)\dd u ,
\]
where $\sigma$ is surface measure on the unit sphere in $E$. By spherical decay the bound is $O(r^{h+1}d^{s-2}(1+d|\xi|)^{-(s-1)/2})$. It also holds with the extra factor
\[
               C(r/d^2)^j(1+d|\xi|)^j .
\]
Indeed take the Taylor remainder in $u$ of degree $j-1$ by the vanishing moments. Each derivative costs $O((r/d^2)(1+d|\xi|))$, using the same spherical decay for smooth angular amplitudes after differentiation. Taking the smaller estimate gains $(r/d^2)^{(s-1)/2}$ relative to $r^{h+1}d^{s-2}$, which proves~\eqref{Qcost}.

On this chart multiply $P(\partial)Q$ by the smooth function $A/\Delta$ and extend this multiplier smoothly with a cutoff equal to one on the support of $Q$. Subtract from the torus Haar density $c_0 A^2$ the function
\[
                  c_0\,2^{-h} A(A/\Delta)P(\partial)Q .
\]
By~\eqref{harmonic} the new density is nonnegative, vanishes on~\eqref{ann}, and is bounded by a fixed multiple of the old density. For its moment cost, every frequency $\xi$ of $A\chi_\pi$ has $|\xi(v_j)|\gg1$ for all $j$ by the shifted dominant weight formula. Thus
\[
              |P(\xi-\eta)|\ll d_\pi (1+|\eta|)^h .
\]
The Fourier coefficients of the fixed smooth multiplier are absolutely summable with this weight. Convolution and~\eqref{Qcost} give cost $O(L_\partial)$ for every normalized character, including mass. Normalization proves the first exact obstruction.

\subsection{Removing a complete shell with exact low moments}

Let $U$ be the projected torus shell of~\eqref{ann} and let $P_M$ be convolution with a real even smooth Fourier cutoff equal to one on frequencies of size at most $C_8(1+M)$, sufficient for every $A^2\chi_\pi$ with $N_\pi\le M$. Take the cutoff from a fixed compactly supported smooth function by dilation. Its kernel is bounded in absolute value by $C_J M^s(1+M\dist(\theta,0))^{-J}$, by periodization. For $Mw\le c$ we have
\[
                   \|P_M(\one_U f)\|_\infty\le C Mw\|f\|_\infty .
\]
Indeed the shell has radial thickness $O(w)$, including when $d\ll\sqrt r$. Its intersection with any ball of radius $R\ge w$ has volume $O(w R^{s-1})$, by the cap area bound on each sphere or the full area when the sphere is smaller than $R$. Use dyadic radii starting at $1/M$. For sufficiently small $c$ the operator norm is below $1/3$. Solve $f=1+P_M(\one_U f)$ by a geometric series. Then $f\ge1/2$ and
\[
                     (1-\one_U) f=1-(I-P_M)(\one_U f).
\]
Multiplying the original Haar density by this nonnegative function removes the shell and preserves every required moment exactly. This finishes Theorem~\ref{edge}.

\section{Interior trace disks and the exceptional fiber}\label{interior}

The exponent for a fixed interior target is different again. There is exactly one exceptional pair of rank and target for the discrepancy law.

\begin{theorem}\label{inside}
Let $n\ge3$ and $z$ be any fixed interior point of the trace figure of $\SU(n)$. Put $E_z(r)=\{g:|\tr(g)-z|\le r\}$ and
\[
     L_z(r)=
       \begin{cases}
       r^8 & n=4,\ z=0,\\
       r^{(D+2)/2}&\text{otherwise}.
       \end{cases}
\]
Then $\mu(E_z(r))\asymp_z r^2$. For sufficiently small $r$, formula~\eqref{trbound} holds for $E_z(r)$ with $w=r$ and $L_\partial=L_z(r)$, allowing the constants to depend on $z$. The absolute relative error has the same order for $Mr\ge1$, $B\le L_z(r)$. A law with exact moments through $M$ can miss the disk if $Mr\le c_z$.
\end{theorem}

We first prove the result outside the exceptional case. For the upper estimate the Jacobian calculation in Lemma~\ref{trgeom} gives a bounded planar density, since $A^2$ divided by the Jacobian is bounded on the full torus. Thus the weighted measure of a layer of trace thickness $\epsilon r$ is $O(\epsilon r^2)$. The same holds for angular distance $\epsilon r$ from the boundary since $T$ is Lipschitz. Larger neighborhoods of radius $tr$ have measure $O((1+t)^2r^2)$. The ball bracket argument of Section~\ref{roundupper} applies verbatim with $V=r^2$ and $L=\sqrt V r^{D/2}$. At every preimage of an interior point at least one directional derivative of $T$ is nonzero, since the only rank-zero points are scalar matrices. A finite cover by charts with a uniformly nonzero real directional derivative after rotation gives volume $O_z(rR^{s-1})$ for the intersection of the inverse image with any ball of radius $R\ge r$. Use the last argument of Section~\ref{trholes} for the exact cutoff assertion. This assertion includes the exceptional case.

\subsection{A curved part of the fiber}

Let $V_\theta$ be the kernel of $\dd T$ on the sum-zero plane at a rank-two point. For $c\in\C$ of modulus one write $T_c=\Re(\bar c T)$. We need a point at which the Hessian of $T_c$ restricted to $V_\theta$ is nonsingular. The restriction here is of the ambient Hessian, the second fundamental form paired with a normal.

\begin{lemma}\label{regularfiber}
Except when $n=4$ and $z=0$, the fiber over an interior $z$ contains a point with distinct eigenvalues and a direction $c$ such that
\[
     \rank \dd T=2,\qquad
     \det(\nabla^2 T_c|_{V_\theta})\ne0,\qquad
     P(\dd T_c)\ne0 .
\]
The empty determinant is one.
\end{lemma}

\begin{proof}
Work first with repeated angles, referring to the entries of one distinct eigenvalue as a block. In the compact alcove $\sum\theta_i=0$, $\theta_1\le\cdots\le\theta_n\le\theta_1+2\pi$, maximize $\theta_n$ over the fiber. At most three blocks occur at this maximum. Indeed if there are at least four, increase the block containing the last entry and adjust three other blocks to preserve the sum and the complex trace. The three columns, up to multiplicities, consist of one and the two coordinates of $i\ee^{i\theta_j}$. They are independent since three distinct points on a circle are noncollinear. The implicit function theorem applies also if the first and last angles differ by $2\pi$, moving them as one block.

At any three-block point the tangent kernel consists precisely of the within-block sum-zero vectors. The Hessian on these spaces is diagonal with scalars $-\Re(\bar c\ee^{i\theta_j})$, nonzero for a generic $c$. After a small splitting of repeated angles within their blocks we can adjust the three means to retain the given sum and trace by the same invertible matrix. The Hessian condition stays open. The final condition on $P$ follows by avoiding finitely many directions $c$ once the entries are distinct.

One block gives a cusp. Two blocks with a singleton give a boundary point. It remains to treat two blocks of sizes $p,q\ge2$, with eigenvalues $U=\ee^{ia}$ and $W=\ee^{ib}$ distinct. Split them into four blocks of sizes $p-1,1,q-1,1$ with respective angles
\[
 a+u-x,\quad a+u+(p-1)x,\quad
 b-(p/q)u-y,\quad b-(p/q)u+(q-1)y.
\]
This preserves the sum. The trace difference equals
\[
 ip(U-W)u-\tfrac12\big(p(p-1)U x^2+q(q-1)W y^2\big)
                         +O(u^2+|x|^3+|y|^3).
\]
Solve its component along $i(U-W)$ for $u=O(x^2+y^2)$. The remaining component, paired with $U-W$ by the real inner product, has quadratic term
\[
       -\tfrac12(1-\Re(U\overline W))
             (p(p-1)x^2-q(q-1)y^2).
\]
Substitute $y=xv$ and divide by $x^2$. Analyticity and the implicit function theorem give two arcs of the exact fiber with $v(0)=\pm\sqrt{p(p-1)/(q(q-1))}$. At small nonzero $x$ the four blocks are distinct.

At least one such arc is not a straight line, except possibly for $p=q=2$ and $U=-W$. Indeed a line has constant velocities in the four blocks since $x$ is itself a linear coordinate. They would be $-1,p-1,-v(0),(q-1)v(0)$, all nonzero. For the trace to be constant, the weighted sum of the initial eigenvalues at each speed must be zero, by independence of exponentials. This requires $U=-W$ and, on summing the cancellations, $p=q$. If $p=q\ge3$ use $v(0)=-1$, for which the four speeds are distinct.

On the chosen nonlinear arc the restriction to the four means of the sum and the two trace coordinates has rank three. At a point of nonzero acceleration the Hessian of at least one real trace component is nonzero on the tangent line of the arc. Otherwise differentiating the constraints twice gives an acceleration along the tangent line, which would be zero because the $x$ coordinate has derivative one and second derivative zero. The full tangent kernel is the sum of that line and the within-block sum-zero spaces. All mixed terms between these summands vanish. Choose $c$ avoiding the finitely many scalar degeneracies and then split repeated angles as above. This proves the lemma.
\end{proof}

A neighborhood of this point already gives $\mu(E_z(r))\gg_z r^2$ by submersion. The remaining issue for the lower bound is that good curvature for one normal need not imply good curvature for the other Fourier directions. We give a device for keeping just the gain that is available at the chosen normal.

\subsection{A differential operator for the fiber variables}

Let $k=s-2$. In a fixed small chart of Lemma~\ref{regularfiber} use coordinates
\[
      \theta=\Theta(X,v),\quad X\in\R^k,\quad v\in\R^2=\C,\qquad
      T(\Theta(X,v))=z+v .
\]
The variables $X$ may be taken linear in $\theta$. For a covector $\xi$ put
\[
       D_\theta(\xi)
       =\det\left(\partial_{X_iX_j}^2\langle\xi,\Theta(X,v)\rangle
                                                       \right)_{i,j=1}^k .
\]
It is a homogeneous polynomial of degree $k$ in $\xi$ with smooth coefficients. At the selected covector $\xi_0=\dd T_c$ it is nonzero, by differentiating the fiber equations twice. Center the chart at that point with $X=0$, and put $v=\rho c\ee^{it}$ with $t$ small.

\begin{lemma}\label{damping}
For a sufficiently large fixed even integer $N$ and a smooth amplitude $\psi$ supported on a sufficiently small fixed $(X,t)$ patch, uniformly for $\rho\asymp r$ and $|\omega|=1$,
\[
 \left|\int \ee^{iR\langle\omega,\Theta(X,\rho c\ee^{it})\rangle}
         D_\theta(\omega)^N\,\psi(X,t)\dd X\dd t\right|
       \ll (1+R)^{-k/2}(1+rR)^{-1/2},\qquad R\ge0 .
\]
The constant is uniform for bounded smooth families of amplitudes.
\end{lemma}

\begin{proof}
We detail the uniform estimate in $X$ used outside the selected cone. For a smooth phase $\varphi$ with bounded derivatives on a fixed box, let $D_*=\det\varphi''$. For sufficiently large fixed $m$, the integral with amplitude $D_*^m\psi_0$ is $O((1+R)^{-k/2})$ uniformly. When $k=0$ this is immediate. Otherwise split into dyadic sets $|D_*|\asymp\eta$ with smooth cutoffs, ignoring the zero set on which the amplitude vanishes. Cover by $O(\eta^{-k})$ balls of radius $c\eta$ for $0<\eta\le1$, with a smooth partition. On each ball touching that set the least singular value of the Hessian at a chosen point is $\gg\eta$, and its variation on the doubled ball is smaller than half this bound. Thus two points separated by $u$ in this ball have gradients separated by $\gg\eta|u|$.

For explicit control of constants, square the integral on one ball and write the second point as the first plus $u$. The difference phase has gradient of size $\gg\eta |u|$ and derivatives of positive order $O_j(|u|)$. Integrating by parts $k+1$ times in the first point gives a bound
\[
        C_m\,\eta^{2m-C_k}(1+R|u|)^{-k-1}
\]
for the inner integral, using the trivial estimate for $R|u|\le1$. Here $C_k$ is fixed independently of $m$. Indeed only $k+1$ derivatives are used on the two amplitudes, their cutoffs cost fixed powers of $\eta^{-1}$, and the normalized difference gradient has reciprocal norm $O(\eta^{-1})$. Integrating in $u$, taking the square root, summing over balls and then summing in $\eta$ proves the assertion for large $m$. Bounded larger determinants need just a fixed cover.

Near the two directions $\pm\xi_0/|\xi_0|$, the Hessian in $X$ is nonsingular uniformly. At the central point, $\xi_0$ annihilates $\Theta_X$ and pairs with $\Theta_v$ as the functional $v\mapsto\Re(\bar c v)$. The stationary point in $X$ therefore exists on an enlarged chart for nearby directions and parameters, by the implicit function theorem. After taking the stationary value, the second derivative of the phase in $t$ has magnitude $\gg r$. In fact its leading term is the pairing with $\Theta_v(-\rho c\ee^{it})$, and the terms from two first derivatives of $v$ and from the moving stationary point are $O(r^2)$. Uniform stationary phase in $X$ gives a leading term of size $R^{-k/2}$ with smooth bounded amplitude in $t$ times this reduced oscillation, and remainder $O(R^{-k/2-1})$ for $R\ge1$. The second derivative estimate in $t$ gives the extra $(1+rR)^{-1/2}$ factor. These are the ordinary stationary phase and one-dimensional oscillatory integral estimates of \cite[Chapter VIII]{Stein}. For $k=0$ apply only the latter.

Off these cones, on making the patch small, either an $X$ derivative is bounded away from zero or the $t$ derivative has magnitude $\gg r$. This follows from the spanning tangent vectors $\Theta_X,\Theta_v(ic)$ and compactness in $\omega$. In the first case integrate by parts in $X$. In the second case, if $rR\ge1$, integrate once in $t$ for a gain $(rR)^{-1}$. The remaining amplitudes contain at least $N-1$ factors of $D_\theta(\omega)$ with uniformly smooth other coefficients since all positive $t$ derivatives of the phase are $O(r)$. Apply the preceding determinant estimate in $X$ with $N-1$ sufficiently large. For $rR<1$ use that estimate directly. This proves the lemma.
\end{proof}

\subsection{A perturbation in the trace layer}

Choose an integer $j\ge (k+1)/2$, and set $m_1=kN+j$. Take a fixed direction $u$ with $\xi_0(u)\ne0$. Let $\mathcal D$ be the differential operator with coefficients on the left whose polynomial in the derivatives is $D_\theta(\xi)^N\xi(u)^j$. Write $\mathcal D^*$ for its formal adjoint with respect to flat volume. Put $a=r\tau$, $0<\tau<c_1$, and form
\[
       F_0=a^{h+m_1}\mathcal D^*
                \big(\psi(X,t)\phi((\rho-r)/a)\big),
\]
where $\psi$ is a nonzero nonnegative cutoff on the chosen patch and $\phi$ is a real smooth bump in $(-1,1)$ with $\phi^{(h+m_1-1)}(0)\ne0$.

The density $A P(\partial)F_0$ is uniformly bounded with derivative $O(1/a)$, is supported in a set of volume $O(ra)$ in a regular chart and has integral of magnitude $\gg ra$ on $\rho\le r$. Indeed after scaling the derivatives by $a$, terms missing the radial profile cost $O(a/r)$ because the other derivatives are taken on the angular scale $r$ or larger. The leading term has coefficient up to sign
\[
       A\,P(\dd\rho)\,D_\theta(\dd\rho)^N\,
                          (\dd\rho(u))^j\,\psi .
\]
Every factor preceding $\psi$ has fixed nonzero sign on the patch. Integrate first in $\rho$ with volume a smooth positive factor times $\rho\dd\rho\dd t\dd X$, as in Section~\ref{roundlower}.

To allow arbitrary frequency decay, convolve $F_0$ with a smooth probability bump of radius $\epsilon a$ in angle space to obtain $F$. For small fixed $\epsilon$ the changes to the density have $L^1$ norm $O(\epsilon ra)$ by the derivative bound for $P(\partial)F_0$ and the support size. All supports remain in the regular chart. This convolution takes place after the differential operator, so no derivative of its symbol is needed for the high frequency cutoff.

Taking the Fourier transform transfers the adjoint onto the exponential. For $R=|\xi|>0$ the factor $D_\theta(\xi/R)^N$ now occurs inside the integral exactly as in Lemma~\ref{damping}. That lemma, radial integration and the convolution yield
\[
 |\widehat F(\xi)|\ll_J
    a^h ra\,(aR)^{m_1}(1+aR)^{-J}
          (1+R)^{-k/2}(1+rR)^{-1/2}
       \ll r^{(D+2)/2}\tau^{(D+1)/2}.
\]
For the last estimate bound the last two factors by $R^{-k/2}(rR)^{-1/2}$ and use $m_1\ge(k+1)/2$. The zero coefficient vanishes. Thus~\eqref{derivpert} proves the moment lower bound. For the finite cutoff use the same patch and the wave $\sin(C(1+Mr)(\rho-r)/r)$ with smooth cutoff in $X,t,(\rho-r)/r$. Remove the low modes on a rational line transverse to the layer as in Section~\ref{trholes}. Along the line $\rho$ has first derivative bounded away from zero and derivatives of order $j$ bounded by $O_j(r^{1-j})$ on the patch. The support has line length $O(r)$ per period there by the submersion coordinate in a fixed transverse direction. After scaling, the identical integration by parts argument applies. This proves Theorem~\ref{inside} except for the zero trace of $\SU(4)$.

\section{The zero trace of the four-dimensional representation}\label{four}

At zero trace the eigenvalues of an element of $\SU(4)$ come in opposite pairs. Indeed the characteristic polynomial has no term of degree three, and by unitarity and determinant one the degree-one coefficient vanishes as well. In angle coordinates the fiber is therefore a union of straight lines. This accounts for the missing half-power in $L_0(r)$ in Theorem~\ref{inside}.

Use a finite torus cover with coordinates $x,y,z'$ given by the four angles
\[
 x+y+z',\quad x-y-z',\quad -x+y-z',\quad -x-y+z'.
\]
The map from the three circles is surjective by its differential. Here $z'$ is an angle, and the trace target is zero. Direct multiplication gives
\begin{align*}
 T&=4(\cos x\cos y\cos z'-i\sin x\sin y\sin z'),\\
 |A|&=C\prod_{i<j}|\sin^2 x_i-\sin^2 x_j|,
        \qquad (x_1,x_2,x_3)=(x,y,z').
\end{align*}
The six coroots in these coordinates are proportional to the six pairwise sums and differences of coordinate vectors. Passing to this finite cover in~\eqref{lone} only changes the lattice by finite index. Lower constructions can be made on the cover and pushed forward.

Order the absolute cosines increasingly as those of $x,z',y$. Interchanging sines and cosines simultaneously and permuting variables if needed, take $|\cos z'|\le 1/\sqrt2$. Indeed a translation of all three coordinates by $\pi/2$ interchanges the products up to sign, preserving both $|T|$ and $|A|$. Use finitely many branches for the trigonometric coordinates, assigning ties by disjoint endpoint conventions. On the trace disk, $|\sin y|\ll r$ since the other two sines are bounded below. Thus $|\cos x\cos z'|\ll r$.

Split into dyadic ranges $|\cos z'|\asymp t$, $\sqrt r\lesssim t\le1$, including $|\cos z'|\ll\sqrt r$ in the last range at $t\asymp\sqrt r$. In that last range $|\cos x|\le|\cos z'|$. In each piece the coordinate widths, denominator and volume bound are
\begin{equation}\label{fourwidth}
       r/t,\quad r,\quad t,\qquad |A|\ll t^2,\qquad
                     V_t=r^2 t^4 .
\end{equation}
Here and below ``width'' permits a constant multiplier. We use coordinates centered at the nearby zeros of $\cos x,\sin y,\cos z'$ on each branch.

The weighted volume within distance $\epsilon\le1$ of the boundary in the norm scaled by these widths is $O(\epsilon V_t)$. The sorting cuts and dyadic cuts are finitely many planes per piece in these coordinates, since comparisons of absolute cosines reduce to linear angle inequalities on branches. Within a bounded scaled box they satisfy the stated volume estimate at any orientation. For the trace boundary the function $|T|^2/r^2$ has bounded derivatives of all fixed orders on this enlarged box and gradient bounded below near level one in the scaled coordinates. In fact if the sine product has size $\gg r$, differentiation in the scaled $y$ coordinate gives the bound since the cosine contribution to this derivative is $O(r^2)$. Otherwise the cosine product has size $\gg r$, so $|\cos z'|\gg t$ and differentiation in the scaled $x$ coordinate gives the bound. The sine contribution to that derivative is $O((r/t)^2)$. A fixed subdivision on the scale of the bounded second derivatives and integration in a nonvanishing derivative direction give the volume estimate. For larger distances the volume grows at most polynomially in the distance times $V_t$, by~\eqref{fourwidth} and the sine product formula for $A$.

Use the brackets of Section~\ref{trsharp} at resolution $Z$ in this scaled norm. The frequency widths are $O(Zt/r),O(Z/r),O(Z/t)$. Their product is $O(Z^3/r^2)$ and $|P(\xi)|\ll Z^6 t^2/r^6$ on these frequencies, allowing the bounded shifts by $A$. Indeed the two differences or sums involving just $x,z'$ each cost $O(Zt/r)$ as $t^2\gg r$. Thus the cost at the initial resolution is $O(t^4 r^{-6})$ by~\eqref{lone} and~\eqref{fourwidth}, and that of a doubling difference is $O(t^4 r^{-6} Z^7)$. Both estimates and the bracket errors sum over the pieces with no logarithm since $\sum t^4\ll1$. The largest required frequency is $O(Z/r)$. Dividing by $r^2$ gives the upper estimate from
\[
                    C\big(Z^{-1}+ B r^{-8} Z^7\big).
\]
As before use an enlarged radius at bounded $Mr\ge1$. The next patch also shows that $\mu(E_0(r))\gg r^2$.

For the lower bound take $x=\pi/2+rX$, $y=rY$ and $z'$ near a fixed angle strictly between $0$ and $\pi/4$. In these variables $|T|^2/(16r^2)$ tends smoothly to
\[
                    X^2\cos^2 z'+Y^2\sin^2 z'.
\]
At level $1/16$ the positive graph $X=F(Y,z')$ has nonsingular Hessian at $Y=0$. Its $YY$ derivative is negative, its $z'z'$ derivative is positive since $F(0,z')=\sec(z')/4$, and the mixed derivative vanishes. Take $Y$ small and nonzero with $0<|F_Y|<1/2$. Shrink to a fixed patch. For small $r$ the exact graph $F_r$ is smooth with uniformly nonsingular Hessian, $|A|\asymp1$, and
\[
               q=x-\pi/2-r F_r(y/r,z')
\]
has nonzero derivatives bounded away from zero on all six coroots. Indeed its gradient is $(1,-\partial_Y F_r,-r\partial_{z'}F_r)$. Inside is $q<0$. The inner part of a layer of fixed small thickness in $q/r$ has volume $\gg r^2$.

Put $a=r\tau$ and use the primitive $a^7\partial_x(\psi(Y,z')\phi(q/a))$ in~\eqref{derivpert}, with $\phi^{(6)}(0)\ne0$ and $\psi$ a nonnegative nonzero patch cutoff. Exactly as in Section~\ref{trholes} this gives bounded density and an integral of magnitude $\gg r^2\tau$ on the disk. Its Fourier coefficients are at most
\[
     C a^6 r a\,(a|\xi_x|)(1+r|\xi_x|)^{-1}
                                      \ll r^8\tau^8
\]
by integration in $x$ and stationary phase in $(Y,z')$ on the graph. The nonsingular Hessian suffices on a small patch, since gradients of the phase without its linear part are separated proportionally to point separation there. For the cutoff term use the periodic $x$ lines and the corrected wave of Section~\ref{trholes} with width $r$. This completes the exceptional case and proves Theorem~\ref{inside}.

\section{Real trace intervals for the symplectic group}\label{symtrace}

We give the real counterpart for the other classical family occurring in hyper-Kloosterman sums. Put $G=\Sp(2g)$, $s=g$, $h=g^2$ and $D=g(2g+1)$. The trace is $T=2\sum_{i=1}^g\cos\theta_i$. For a fixed target $z\in[-2g,2g]$, write $E_z(r)=\{|T-z|\le r\}$.

\begin{theorem}\label{real}
For sufficiently small $r$ use the parameters
\[
\begin{array}{c|ccc}
 & V & w & L\\ \hline
 |z|=2g & r^{D/2}&\sqrt r&r^{D/2}\\
 g=2,\ z=0 &r&r&r^4\\
 \text{all other interior targets}&r&r&r^{(D+1)/2}.
\end{array}
\]
Then $\mu(E_z(r))\asymp_z V$. The sharp relative deficit is
\[
       \asymp_z\min\{1,(Mw)^{-1}+(B/L)^{2/(D+1)}\}.
\]
The order also holds for absolute relative error if $Mw\ge1$ and $B\le L$. At the two endpoints a law missing the interval exists if $Mw\le c$ or $B\ge C L$.
\end{theorem}

\begin{proof}
At an endpoint, translate by a central element if necessary. In coordinates $\theta=\sqrt r X$ the function $(2g-T)/r$ tends smoothly on bounded sets to $|X|^2$. The full inverse image stays in a bounded set of these coordinates by positivity of the cosine deficits. The rescaled denominator $r^{-h/2}A$ tends to a nonzero constant times the product of the positive linear roots. Thus a regular boundary patch avoiding every coroot orthogonality has the same properties as the spherical patch in Section~\ref{roundlower}, with angular radius $\sqrt r$. The weighted volume and layer bounds of Lemma~\ref{volume} follow by polar integration and uniform radial transversality near $|X|=1$. Use the same brackets and lower constructions, with $(2g-T)/r-1$ as the radial variable at the boundary. More explicitly, the levels near one are radial graphs converging smoothly to spheres, so their smooth densities have the uniform surface Fourier decay used in~\eqref{shelltransform}. The scaled normal derivatives on a small cap have fixed nonzero signs, and the lower bound by the corrected wave uses the same nonstationary phase estimate. The containing ball of radius $C\sqrt r$ gives the exact holes by Theorem~\ref{round}.

For an interior target the Haar density in $x_i=\cos\theta_i$ on the ordered chamber is a constant times
\[
             \prod_i(1-x_i^2)^{1/2}\prod_{i<j}(x_i-x_j)^2 .
\]
It is bounded. Its integral over a trace interval of length $u$ is $O(u)$ by integration in one variable, and is $\gg_z r$ for the indicated interval by taking distinct interior coordinates with sum $z/2$. This gives the angular layer estimates by the Lipschitz property of trace. Isotropic brackets of width $r/Z$ give the asserted upper bound with $L=\sqrt r\,r^{D/2}$ for ordinary interior targets.

For the corresponding lower bound we exhibit a regular patch at level $z$ with nonzero Gaussian curvature and all coroots transverse. When $z\ne0$ start with $x_i=z/(2g)$, so the Hessian on the level tangent space is definite. Perturb subject to the sum constraint so the $x_i$ are distinct and no two have the same absolute value. For $z=0$ and $g\ge3$ take $x_1,\ldots,x_{g-1}$ small positive and $x_g$ their negative sum, making the absolute values distinct. The diagonal matrix with entries $x_i$ restricts nonsingularly to the orthogonal complement of $(\sin\theta_i)_i$, since
\[
          \sum_i\frac{\sin^2\theta_i}{x_i}
            =\sum_i\frac1{x_i}\ne0 .
\]
This follows by solving for a possible kernel vector as a multiple of $(\sin\theta_i/x_i)_i$. The positive sines are distinct, so all coroots are transverse. In rank one the curvature condition is empty, including at zero.

On a fixed smaller patch the nearby levels share these properties. Use $q=T-z-r$, $a=r\tau$, a smooth patch cutoff $\psi$, a unit vector $u$ transverse to the levels and the primitive
\[
        a^{h+j}\partial_u^j(\psi\phi(q/a)),\qquad
                 j=\lceil(s-1)/2\rceil,
\]
in~\eqref{derivpert}. Choose $\phi$ as in Section~\ref{roundlower}. Its differentiated density has bounded size and integral $\gg a$ in absolute value on $E_z(r)$. The surface Fourier estimate on the levels gives a bound on the primitive's transform of
\[
       C_J a^{h+1}(a|\xi|)^j
          (1+|\xi|)^{-(s-1)/2}(1+a|\xi|)^{-J}
          \ll a^{(D+1)/2}
\]
by exactly the Laplacian and coarea argument in~\eqref{shelltransform}. To obtain the last frequency factor, observe that after applying powers of $1-a^2\Delta_E$ the terms are fixed smooth coefficients times derivatives of the bump in $q/a$ with bounded prefactors, hence are uniformly smooth tangentially. The corrected cutoff wave on a transverse periodic line as in Section~\ref{interior} gives the other lower term.

It remains to treat $g=2$ and $z=0$. Use the torus cover $\theta_1=x+y$, $\theta_2=x-y$. Then
\[
      T=4\cos x\cos y,\qquad
      |A|=C|\sin x\sin y\,(\sin^2 x-\sin^2 y)|.
\]
The coroot directions are the two axes and the two diagonals. Order $|\cos x|\le|\cos y|$ and split into $|\cos y|\asymp t$ down to $t\asymp\sqrt r$, including all smaller values at the last scale. The widths are $r/t,t$, the denominator is $O(t^2)$, and the volume bound is $V_t=rt^4$. The layer of relative thickness $\epsilon$ in the scaled norm has weighted volume $O(\epsilon V_t)$ as in Section~\ref{four}. Indeed on the trace boundary $|\cos y|\gg t$, so the derivative in the scaled $x$ coordinate of $T/r$ is uniformly nonzero. Sorting and interval cuts are planes after choosing branches.

The frequencies of the brackets have widths $O(Zt/r),O(Z/t)$. Hence $|P(\xi)|\ll Z^4t^2/r^3$. Their initial cost is $O(t^4r^{-3})$ and the cost of a doubling difference is $O(t^4r^{-3}Z^{9/2})$ by the same lattice count and weighted $L^2$ estimate. Summing over $t$ and dividing by $r$ gives $O(Z^{-1}+B r^{-4} Z^{9/2})$, yielding the asserted upper bound.

Finally take $x=\pi/2+rX$ and $y$ near a fixed angle in $(0,\pi/4)$. A boundary branch is $X=F_r(y)$ with smooth limit $\sec y/4$. Its first and second derivatives are bounded away from zero. For $q=x-\pi/2-rF_r(y)$ the coroot derivatives have size comparable to one except for the $y$ derivative, of order $r$. With $a=r\tau$ take
\[
              r^{-1}a^5\partial_x(\psi(y)\phi(q/a))
\]
as primitive with $\phi^{(4)}(0)\ne0$. The $y$ derivative costs $r/a$ when it hits the profile and $O(1)$ on smooth coefficients. Thus the differentiated density is bounded and has integral of magnitude $\gg a$ on the interval by the leading normal term. The Fourier transform of the primitive is bounded by
\[
        C_J r^{-1}a^5(a|\xi_x|)(1+r|\xi_x|)^{-1/2}
                  (1+a|\xi_x|)^{-J}
                     \ll r^4\tau^{11/2}
\]
by the second derivative test in $y$ after integrating in $x$. Corrected waves on the $x$ lines again give the cutoff lower bound. This finishes the proof.
\end{proof}

\section{Unconditional finite field consequences}\label{finite}

Fu, Lau and Xi \cite[Theorem 1.2 and (4.3.1)]{FLX} give a useful source of the required moments. Take a fixed smooth geometrically connected variety of positive dimension over $\mathbb F_q$ and a punctually pure weight zero lisse sheaf as in that theorem, with equal connected arithmetic and geometric monodromy. Write $G$ for a compact form. For the empirical distribution of the classes over $\mathbb F_{q^a}$ put $Q=q^a$. Their estimate (4.3.1), divided by the point count, gives~\eqref{test} with $B=C Q^{-1/2}$ for every nontrivial character. One can apply all the preceding compact group estimates to this single input. For example, for $G=\Sp(2g)$ the ordered eigenangle discrepancy is
\[
                         O(Q^{-1/(4g)})
\]
instead of the power $1/(2g^2+2)$ with logarithms from the general small-box bound. The improvement holds on the common coordinate boxes, and the new bound permits arbitrary intervals on the sorted angles. Theorem~\ref{trans} also gives a single position-dependent allocation when $D>2$.

Consider now normalized hyper-Kloosterman sums over fields of odd characteristic, with $n\ge2$ fixed and $\psi$ any nontrivial additive character. Use the sign convention
\[
  K_n(a)=(-1)^{n-1}q^{-(n-1)/2}
       \sum_{\substack{x_1,\ldots,x_n\in\mathbb F_q^\times\\
                        x_1\cdots x_n=a}}
                                  \psi(x_1+\cdots+x_n).
\]
These are traces of classes in $\SU(n)$ for odd $n$ and $\Sp(n)$ for even $n$. By the monodromy and equidistribution results of Katz \cite[Theorems 11.1 and 11.4, Corollary 11.3]{Katz} the empirical classes over $a\in\mathbb F_q^\times$ satisfy~\eqref{test} with $B\ll_n q^{-1/2}$. See also \cite[Section 9]{Om} for the explicit normalization, and \cite[Example 4.5]{KU}. Thus both the field and the character may vary. In the even case omitting the sign reflects the real target.

\begin{corollary}\label{Kloost}
For $E$ a trace disk or interval as in Theorems~\ref{edge}, \ref{inside} and~\ref{real}, let $L$ be the corresponding threshold and $D$ the dimension of the group. For $q^{1/2}L\ge C$,
\[
 \#\{a\in\mathbb F_q^\times:|K_n(a)-z|\le r\}
      =(q-1)\mu(E)\left(1+O\big((q^{1/2}L)^{-2/(D+1)}\big)\right).
\]
For complex boundary targets the constants are uniform over the moving point $z$. For fixed interior targets they can depend on $z$. In particular the count is comparable to $q\mu(E)$ at sufficiently large constant multiples of the following scales. For odd $n$ they are
\[
 \begin{array}{c|c}
    \text{fixed interior}&q^{-1/(n^2+1)}\\
    \text{moving boundary}&
          \max\{q^{-1/(n^2-1)}, (d^2/q)^{1/n^2}\}.
 \end{array}
\]
For even $n$ write $D=n(n+1)/2$. The scales are $q^{-1/D}$ at the endpoints, $q^{-1/8}$ for $n=4$ at zero, and $q^{-1/(D+1)}$ for all other fixed interior targets. The relative error tends to zero when the radius divided by the corresponding scale tends to infinity.
\end{corollary}

Indeed the only inversion that depends on a moving parameter is $q^{1/2}r^{n^2/2}\gg d+\sqrt r$, giving the maximum above. For $n=3$ the interior scale is $q^{-1/10}$, the ordinary boundary scale $q^{-1/9}$, and the cusp scale $q^{-1/8}$. At the cusp the Haar mass is of order $r^4$.

Kowalski and Untrau \cite[Proposition 4.6]{KU} obtain a lower count of order $p r^2$ at scale $p^{-1/(3(n^2-1))}$ for odd $n$ over a prime field, when the target has a representative with at least three distinct eigenvalues. The smooth-image $W_\infty$ bound in \cite[Sections 7--9]{Om} already gives the improved fixed interior scales for the generic complex and real cases by enlarging and shrinking the target. The distinction here is the sharp relative discrepancy order, the improved scales at the boundary including moving targets, and the exceptional real central interval for $n=4$. For instance, at a fixed complex interior point the support bound alone gives exponent $2/(D+2)$ on the ratio $q^{-1/2}/L$, compared with $2/(D+1)$ here. The bounds on eigenangle boxes use different input from the geometry of a trace disk. No sharp lower error is asserted for a specified family of sums.

The same spatial brackets work for the number field measures of Theorem~\ref{primes} whenever the quotient has the indicated group. In relative units the result is $O((T_p L)^{-2/(D+1)})$ for $T_p L\ge2$, in either norm of~\eqref{time}. To check this, use the same temporal decomposition with $L_*=L$. In place of~\eqref{square} use the characters matching the Fourier support of each bracket after multiplication by $A$. The sum of their squared dimensions is bounded by a constant times the lattice count times the squared bound for $P$, by Lemma~\ref{weyl}. This is exactly the Cauchy--Schwarz bound already used at each resolution. For the exceptional cases sum over the dyadic pieces using the summable factors $t^4$. The restrictions $T_p L\ge2$ keep all frequencies polynomial in $X$. This argument gives the norm for each target and radius with the stated uniformity of constants.

\section{Realization by distinct primes}\label{selection}

The lower examples so far are probability laws. We show that one can require arithmetic support and equal weights, even with tests of unbounded degree. Grenfell \cite[Section 4]{Gren} uses tuples of Legendre traces, and \cite[Sections 5 and 6]{Om} studies sample sizes and rounding. We impose distinctness of the underlying primes and a positive proportion condition. The required range in $X$ is polynomial and we do not optimize its degree.

\begin{theorem}\label{choose}
Assume the arithmetic hypotheses of Section~\ref{arithmetic} and suppose $G^\circ$ is semisimple of positive dimension. For fixed $C_9$ there is $C_{10}$ with the following property. Let $\sigma$ be a class law of density at most $C_9$ relative to Haar. Given small $\eta>0$ and $X\ge\eta^{-C_{10}}$, one can select $\gg X/\log X$ distinct good places with norms in $(X,2X]$ whose equally weighted class law $\sigma'$ satisfies
\[
      \sup_\pi\frac{|\langle \sigma'-\sigma,\chi_\pi\rangle|}
                         {d_\pi}\le\eta .
\]
At the same time the errors $|\sigma'(C)-\sigma(C)|$ are at most $\eta$ for balls, for the polyhedral events of Theorem~\ref{flat} with a fixed list of normals and fixed complexity, and for all trace disks in $\SU(n)$, $n\ge3$, or trace intervals in $\Sp(2g)$. If one specified such event has $\sigma$-mass zero, it can be required to contain no selected class.
\end{theorem}

\begin{proof}
On each of the finitely many tori take a half-open fundamental parallelepiped and choose the lexicographically least representative under $\calF$. This selection region is a Boolean combination of boundedly many linear conditions. Indeed there are only finitely many possible period corrections in the parallelepiped for each affine map, and lexicographic comparisons are finite Boolean combinations of such conditions. Cut the region by a grid of mesh comparable to $a=\eta^8$. The resulting disjoint class cells number $O(a^{-s_*})$ with $s_*$ the largest torus dimension. Membership can be tested on the full inverse image using a bounded number of linear conditions from a fixed finite list, by taking unions of translates and applying the finite action. Include a spanning list of grid normals. By Theorem~\ref{primes} for ordinary counts, the number of available places in each cell $Q$ is
\[
       N_X\big(\mu(Q)+O(X^{-c})\big),\qquad
                      N_X=\int_X^{2X}\frac{\dd t}{\log t}
\]
with $c>0$ fixed. Hyperplanes on which the representatives change are included with their exact endpoint conventions.

Discard cells meeting $|A|\le\eta^2$. Their Haar mass is $O(\eta^4)$ because the union lies in $|A|\ll\eta^2$ by Lipschitz continuity and the Haar density is proportional to $A^2$. If an avoidance event is specified, discard also all cells meeting that event. Their additional $\sigma$-mass is $O(a)$, since the event itself has mass zero and the Haar mass of its angular $O(a)$ boundary neighborhood is $O(a)$. For polyhedra this follows from the plane cuts, for balls from the bounded areas of the spheres, and for the trace events from the bounded trace densities and the Lipschitz property. All these bounds are uniform in the offsets, centers and bounded radii. For arbitrary trace disk radii it suffices to use a bounded planar domain, where the arc length inside that domain is bounded independently of the circle.

Take a constant $0<c_1<1/(2C_9)$ and in every remaining cell choose the smaller of the available count and $\lfloor c_1N_X\sigma(Q)\rfloor$ places. The total loss divided by $c_1N_X$ is
\[
               O\left(\eta^4+a+a^{-s_*}(X^{-c}+1/N_X)\right)
                          =O(\eta^4)
\]
for $C_{10}$ large. Thus the selected proportion is bounded below and after normalization the sum of absolute cell mass errors is $O(\eta^4)$. For every stated event the cells crossing its boundary have $\sigma$-mass $O(a)$. This gives the event assertions, including weighted tests with fixed smooth weights by their oscillation in each cell.

For $N_\pi\le\eta^{-4}$ the oscillation of $\chi_\pi/d_\pi$ in a cell is $O((1+N_\pi)a)$ by the differential bound for a unitary representation, using bounded local sections of the linear torus quotient in~\eqref{tor}. For larger frequencies, semisimplicity gives $d_\pi\gg1+N_\pi$ since at least one simple coroot sees a highest weight of comparable size. Lemma~\ref{weyl} now gives
\[
                 |\chi_\pi|/d_\pi\ll (\eta^2 d_\pi)^{-1}
                                       \ll\eta^2
\]
on all retained cells. The discarded cells cost $O(\eta^4)$ in $\sigma$-mass. This proves the simultaneous moment assertion.
\end{proof}

For example take the lower examples of Theorems~\ref{flat}, \ref{round}, \ref{edge}, \ref{inside} and~\ref{real} with all frequencies, using tolerance $B/2$. Their densities are bounded independently of the resolution. In the ranges $B\le L$ of the relative estimates the additive discrepancies are $\gg B^2$. Indeed $V\gg L^2$ in every case, and the power of $B/L$ is at most one. The polyhedral lower bounds also dominate $B^2$. Thus $\eta=B^3$ in Theorem~\ref{choose} transfers these orders to positive proportions of distinct primes, after increasing the fixed power of $B^{-1}$ required for $X$. The exact holes transfer by the avoidance clause. These subsets may depend on the test and tolerance.

The assumption on the identity component matters for unbounded frequencies. For the circle alone, given any finite support, simultaneous approximation makes a nonzero power arbitrarily close to one on every support point. The supremum of the nonconstant normalized moments is then one.

\section*{Acknowledgment}

I asked Astra, an AI assistant from OpenAI, to study the arithmetic tensor curve and to test whether auxiliary results in recent papers could resolve questions beyond the original applications. The calculation of returns on the different sheets of a field extension in Paper VI led to the question of quantitative joint laws for all places over a single prime. Astra selected the discrepancy and transport problems, developed the arguments, checked the literature, wrote and ran the accompanying calculations, and drafted the manuscript. The calculations check finite root data and examples and are not a formal verification of the proofs.

\end{document}